\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={Nonexistence of a measurable Steinhaus set for the planar square lattice},
pdfauthor={David Ganz},pdfcreator={LaTeX},pdfsubject={Harmonic analysis and lattice tilings},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\E}{\mathbb E}
\newcommand{\calA}{\mathcal A}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Nonexistence of a measurable Steinhaus set for the planar square lattice\par}
\par\vspace{6pt}{\large David Ganz\par}
\end{center}
\begin{abstract}
We prove that no Lebesgue measurable subset of the plane meets every isometric copy of the square lattice in exactly one point. Even multiplicity one for almost every rigid motion is impossible.

We prove a correlation limit for every set of finite area with positive mass arbitrarily far from the origin. When the masses of distant dyadic annuli are sufficiently large along a subsequence, we combine a Fourier estimate with a sieve for pairs of squared radii. In the complementary case we integrate over the centers of nearly tangent circles and use partial summation on the remaining arcs. Choosing an annulus of maximal mass among those beyond a given radius controls both orders of the radii.

The moment theorem of Kolountzakis and Wolff gives divergence for orders above $46/27$ with the lattice point estimate they use. It does not give divergence of the first moment. Our argument requires no moment hypothesis.
\end{abstract}

\section{The problem and the argument}\label{intro}
\sectionmark{The problem}

Write $R_\theta$ for rotation by $\theta$ in $\R^2$. For a Borel set $S$ put
\[
 N_S(x,\theta)=\sum_{v\in\Z^2}\ind_S(x-R_\theta v).
\]
The pointwise version of the Steinhaus problem asks for one point in $S\cap(x+U\Z^2)$ for \emph{every} $x\in\R^2$ and $U\in O(2)$. A reflection preserving $\Z^2$ converts each orientation-reversing transformation into a rotation. Thus the count above covers both orientations.

\begin{thm}\label{main}
There is no Borel set $S\subset\R^2$ with $N_S(x,\theta)=1$ for almost every pair $(x,\theta)$ with respect to Lebesgue measure times normalized angular measure. Consequently no Lebesgue measurable set meets every isometric copy of the square lattice in exactly one point.
\end{thm}

For the pointwise problem \cite{Atlas}, replace a proposed Lebesgue measurable solution by a Borel representative. For each fixed rotation the exceptional translations lie in countably many translates of a single null set. The count for the representative is jointly measurable, so Tonelli's theorem gives the almost-everywhere hypothesis.

\subsection{Earlier results}

Jackson and Mauldin constructed a set meeting every copy once \cite{JM1,JM2}. Their survey \cite{JM3} discusses the history and the different regularity questions. For the four vertices of a square, even unrestricted existence fails by Gao, Miller and Weiss \cite{GMW}. For related variants see Mauldin and Yingst \cite{MY} and Srivastava and Thangadurai \cite{ST}.

An early obstruction due to Sierpi\'nski \cite{Sie} concerns bounded open or closed sets. Croft \cite{Croft} and Beck \cite{Beck} excluded bounded measurable sets. Further work on the planar question includes \cite{MR,Ciucu,Kol}. Kolountzakis and Wolff \cite[Theorem~2]{KW} prove that a putative planar tile has divergent moments of all orders $\alpha>46/27$ using the lattice point estimate in their paper. This does not imply divergence of the first moment. We treat rapid decay separately in Section~\ref{fast}.

The dimension and the rank play separate roles. For full lattices $\Z^d$ in dimension $d\ge3$ see \cite{KW,KP,CM}. In the plane, the rank-one group $\Z\times\{0\}$ leads to a condition on line integrals \cite{KPfinite}. Kolountzakis and Pfander \cite{Pf} prove the corresponding obstruction for integrals over affine $k$-planes for $1\le k<d$. At full rank the integral over the entire ambient space gives just the area condition. The argument here retains the individual radii of the nonzero lattice points.

There is also an important distinction between a prescribed pair of rotations and the family of all rotations. For the common fundamental domain problem see \cite{Multi,Grep,Spy}. Two full-rank lattices of equal covolume admit a bounded measurable common fundamental domain. Our proof uses integration over the rotation group twice, first to form a positive measure and then, via Poisson summation, to control its Fourier transform.

\subsection{A limit with a nonsmooth test function}

Let $B$ be the average over $\theta$ of the counting measures on $R_\theta(\Z^2\setminus\{0\})$. Denote its translate by $B_t$, so that
\[
 \int\psi(x)\dd B_t(x)=\int\psi(t+x)\dd B(x).
\]
We use the dyadic partition $\calA_1=\{|x|<2\}$ and
$\calA_T=\{T\le|x|<2T\}$ for $T=2,4,8,\ldots$. For $f=\ind_S$ write
\[
 f_T=f\ind_{\calA_T},\qquad s_T=\int f_T,\qquad g=B*f.
\]
All unmarked integrals in the plane use Lebesgue measure. We first state the analytic result separately.

\begin{thm}[Correlation limit]\label{limit}
There is an absolute $\varepsilon_0>0$ with the following property. Let $S$ be a Borel set of finite area with
\begin{equation}\label{heavy}
 \sup_T T^{1+\varepsilon_0}s_T=\infty .
\end{equation}
There are dyadic $T\to\infty$ with $s_T>0$ such that for every $\phi\in C_c^\infty(\R^2)$,
\begin{align}
 \frac1{s_T}\int\phi(B*f_T)&\longrightarrow\int\phi,\label{weak}\\
 \frac1{s_T}\int\phi(B*f_T)g&\longrightarrow\int\phi g.\label{corr}
\end{align}
In particular the assertion holds whenever $\int |x| f(x)\dd x=\infty$.
\end{thm}

\begin{thm}[Unrestricted correlation limit]\label{all}
Let $S$ be a Borel set of finite area with $s_T>0$ for arbitrarily large dyadic $T$. There is a sequence of such $T$ tending to infinity along which \eqref{weak} and \eqref{corr} hold for every $\phi\in C_c^\infty(\R^2)$.
\end{thm}

Theorem~\ref{limit} treats one branch of Theorem~\ref{all}. If \eqref{heavy} fails, the available power decay makes it possible to estimate the intersections of two families of circles directly. Section~\ref{fast} gives this second argument independently of the smoothing and sieve estimates. The sequence in each case depends only on the annular masses.

The last assertion of Theorem~\ref{limit} follows since failure of \eqref{heavy} implies $\int |x|f(x)\dd x\le 2\sum_T T s_T\lesssim\sum_T T^{-\varepsilon_0}<\infty$. In \eqref{weak} any occupied sequence suffices. The issue in \eqref{corr} is that $g$ need only be locally integrable. Even if $g$ is bounded, convergence on smooth tests alone need not give convergence on $\phi g$. For instance, smooth nonnegative densities on a square can be concentrated on a dense open set of arbitrarily small area while converging weakly to area measure. Place a bump of mass $j^{-2}$ inside the open set in each cell of a $j$ by $j$ subdivision. Testing with the indicator of the open set gives mass one at every step. This is precisely the kind of concentration one must exclude here.

\subsection{The two estimates for Theorem~\ref{limit}}

For an annulus pair write $R$ for the larger radius and $\rho$ for the smaller one. The proof first smooths the factor from $\rho$. The error contains a power saving in $R$ \emph{in addition to} the factor $\sqrt{\rho/R}$. This last factor is needed because after division by $s_T$ an inner annulus can cost roughly $\sqrt{T/\rho}$. The smoothing must still average enough nearby circles to handle a near tangency. We choose different bandwidths according as $\rho<R^{1/5}$ or $\rho\ge R^{1/5}$.

The second estimate bounds the smoothed kernel on pairs of centers by a constant plus a function uniformly bounded in $L^{3/2}$ in either center. Near a rational relation between the centers the kernel can be large. We retain the dependence on the numerator and denominator until the exceptional regions have been integrated. This is the reason for the arithmetic estimates in the middle of the paper.

\subsection{Why the other case is different}

When $s_A\lesssim A^{-1-\delta}$ for some $\delta>0$, the radii carrying mass may be very sparse. Dividing by a small $s_T$ can make the error in smoothing an inner annulus large. We therefore keep both circles exact. At an intersection $x$ of circles about $X$ and $Y$, the reciprocal Jacobian depends on
\[
 \Delta=|\det(x-X,x-Y)|.
\]
First fix the outer center $X$. For small $\Delta$ very few angular directions from $x$ are available for $Y$, and we can integrate over these directions without dividing by $\Delta$. For large $\Delta$ we count the intersections on a circle about $Y$. The rate at which $|x-X|^2$ changes along that circle cancels the reciprocal determinant in the integral used for partial summation. The remaining error can now be multiplied by the mass in the inner annulus. Finally we choose $T$ with $s_T$ at least as large as all later annular masses. When $T$ is the inner radius this choice controls the normalization, and when it is the outer radius the normalization cancels exactly.

\begingroup\small
\makeatletter
\renewcommand*\l@section[2]{\vskip 2pt\@dottedtocline{1}{0pt}{2.2em}{#1}{#2}}
\makeatother
\renewcommand{\contentsname}{Guide to the proof}
\tableofcontents
\endgroup
\clearpage

\section{From correlation to nonexistence}\label{reduction}
\sectionmark{The tiling identity}

\subsection{The averaged comb}
For a positive integer $n$ put $r(n)=\#\{v\in\Z^2:|v|^2=n\}$. In polar coordinates,
\begin{equation}\label{comb}
 B=\sum_{n\ge1}\frac{r(n)}{\pi}\delta(|x|^2-n),\qquad
 \nu=B+\delta_0 .
\end{equation}
Indeed $\delta(|x|^2-n)\dd x$ integrates a test function against half the angular measure on the circle of radius $\sqrt n$. We use the notation with $\delta$ for this measure, including when the center is translated. We will only multiply one such measure by a function specified on its circle. In particular we never form a product of coincident circle measures.

For each fixed $b>0$,
\begin{equation}\label{unit}
 \sup_t B_t(\{|x|\le b\})<\infty.
\end{equation}
For $|t|>2b+2$, only lattice vectors with lengths in $[|t|-b,|t|+b]$ contribute. There are $O_b(|t|)$ such vectors by the disjoint unit squares about them. Each spends a fraction $O_b(1/|t|)$ of a rotation in the disk. Bounded $t$ involves finitely many circles. In particular $B*f$ is locally integrable for $f\in L^1$, with the local norm bounded by a constant times $\|f\|_1$. All convolution identities on such functions are understood almost everywhere. Tonelli applied to absolute values shows that changing a representative on a null set does not change them.

\begin{lem}\label{translate}
For $\psi\in C_c^\infty(\R^2)$,
\[
 \int\psi\dd B_t=\int\psi+O_\psi(|t|^{-1/3})\qquad (|t|\longrightarrow\infty).
\]
\end{lem}
\begin{proof}
The circular mean $a(s)$ of $\psi$ about $t$ at radius $s$ vanishes outside $|s-|t||\le b$ for some fixed $b$. Both $a$ and its first derivative are $O_\psi(|t|^{-1})$ there, by the angular estimate in \eqref{unit} applied also to the gradient. For the counting function of lattice points in the closed disk we use
\begin{equation}\label{gauss}
 N(s)=\pi s^2+O(s^{2/3})\qquad(s\ge1).
\end{equation}
Integrating $a$ against $\mathrm dN$ gives the left side of the lemma for large $t$. The area term integrates to $\int\psi$. Partial integration against the error in \eqref{gauss} gives the result.

For completeness, sandwich the disk indicator between the indicators of disks of radii $s\pm h$ convolved with a nonnegative smooth unit-mass bump of radius $h=s^{-1/3}$. The zero frequency in Poisson summation costs $O(sh)$ beyond the desired area. The divergence theorem followed by one-dimensional stationary phase on the circle gives the disk transform bound $O(s^{1/2}|\xi|^{-3/2})$ for $|\xi|\ge1$, $s\ge2$. Thus the nonzero frequencies cost at most
\[
 C s^{1/2}\sum_{0\ne v\in\Z^2}|v|^{-3/2}(1+h|v|)^{-3}
 \lesssim s^{1/2}h^{-1/2}.
\]
These errors give \eqref{gauss}. For background on the Fourier estimates here and below see \cite{SW,Stein,Hormander}.
\end{proof}

\subsection{Moments and the tiling identity}

Suppose for contradiction that $S$ is Borel and $N_S=1$ almost everywhere. For almost every $\theta$ integrate over $R_\theta[0,1)^2$. The translated squares partition the plane up to their boundaries, giving $|S|=1$. Averaging in $\theta$ gives the exact identity
\begin{equation}\label{tile}
 f+g=1\quad\text{almost everywhere},\qquad f=\ind_S,\quad g=B*f .
\end{equation}

Kolountzakis and Wolff \cite[Theorem~2]{KW} assume a disk counting error $O(r^\beta)$, with $0<\beta<1$, for the number of nonzero lattice points of length at most $r$ relative to $\pi r^2$. Their conclusion for a planar Steinhaus tile is
\begin{equation}\label{kw}
 \int_{\R^2}|x|^\alpha f(x)\dd x=\infty
 \qquad\text{for every }\alpha>\frac{\beta}{1-\beta}.
\end{equation}
Taking $\beta=46/73+\eta$ for arbitrarily small $\eta>0$ gives the range $\alpha>46/27$ recorded there and in \cite[p.~2]{Grep}. Neither the endpoint nor the first moment follows from this substitution. For example, the numerical profile $s_T=cT^{-3/2}$ on dyadic radii, normalized to total mass one, has $\sum_T T s_T<\infty$ but $\sum_T T^\alpha s_T=\infty$ for $\alpha>46/27$. The profile illustrates a gap in the moment implication and makes no assertion about tiling. We will use neither \eqref{kw} nor any stronger moment obstruction.

To check the quantifiers, the tiling identity holds for almost every translation for \emph{each} rotation. Indeed the map
\[
 \theta\longmapsto \sum_{v\in\Z^2} f(R_\theta(\,\cdot-v))
 \quad\text{in } L^1([0,1)^2)
\]
is continuous. Indeed rotations are strongly continuous on $L^1(\R^2)$ by density, and periodization has norm at most one by the triangle inequality and tiling by unit squares. A continuous map equal to the constant function one on a full-measure set of angles has that value everywhere. Equivalently all its nonconstant Fourier coefficients vanish. With Fourier phase $-2\pi i x\cdot\xi$ these coefficients are $\widehat f(R_\theta v)$ for $v\ne0$, giving the usual circular zero condition as well.

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{all}]
We first verify that $s_T>0$ for arbitrarily large $T$. Otherwise $f$ has essentially bounded support, say in a disk of radius $M$. The function
\[
 F(z)=\int_{\R^2} f(x)e^{-2\pi i z x_1}\dd x
\]
is entire, $F(0)=1$, and $|F(z)|\le e^{2\pi M|z|}$. Jensen's formula in a disk of radius between $2L$ and $3L$ with no boundary zeros gives at most $6\pi ML/\log 2$ zeros in $|z|\le L$. But every $\sqrt{j^2+k^2}$ with integers $1\le j\le L/2$ and $1\le k\le\sqrt j$ is a zero by the circular zero condition. For each $j$ these radii lie strictly between $j$ and $j+1$ and are distinct. They give $\gtrsim L^{3/2}$ zeros, a contradiction for large $L$.

For each $T$ the function $B*f_T$ lies between zero and $g$. By \eqref{tile} it vanishes almost everywhere on $S$, and off $S$ we have $g=1$ almost everywhere. Hence for every test function $\phi$,
\begin{equation}\label{equal}
 \int \phi(B*f_T)=\int\phi(B*f_T)g .
\end{equation}
Choose $\phi\ge0$ smooth with compact support and $\int\phi f>0$, possible since $|S|=1$. Divide \eqref{equal} by $s_T$ along the sequence of Theorem~\ref{all}. The two limits are $\int\phi$ and $\int\phi g=\int\phi(1-f)$. Their difference is strictly positive. This proves the first assertion, and the Borel replacement in Section~\ref{intro} proves the second.
\end{proof}

\begin{cor}\label{dense}
For any Borel set of area one the angles at which it tiles almost everywhere form a proper closed subset of the circle. In particular it cannot tile for a dense set of rotations.
\end{cor}
\begin{proof}
Closedness follows from continuity of periodization above. If this closed set were the whole circle, Tonelli would give $N_S=1$ almost everywhere, contradicting Theorem~\ref{main}.
\end{proof}

\begin{rem}
For indicators of area one the averaged identity \eqref{tile} itself would suffice to recover almost-everywhere tiling. Indeed $\int f g=0$. Expanding $g$ as a rotation average of a sum of nonnegative translates, for almost every angle we have $\int f(x)f(x-R_\theta v)\dd x=0$ simultaneously for all nonzero $v\in\Z^2$. Thus the translates for this angle are pairwise disjoint up to null sets. Their multiplicity is at most one almost everywhere and integrates to one over a unit fundamental square. It equals one almost everywhere. This implication explains the role of the indicator in \eqref{equal}. Merely knowing the mean multiplicity for a general nonnegative function gives no such disjointness.
\end{rem}

\section{The two analytic estimates}\label{pair}
\sectionmark{Pair estimates}

We now leave the tiling hypothesis behind. The implicit constants in $\lesssim$ may depend on fixed smooth cutoffs and on fixed exponents. We write $R^{o(1)}$ for a quantity bounded by $C_\eps R^\eps$ for every $\eps>0$. All radius variables indexing annuli are dyadic. Fix $\phi\in C_c^\infty$, $\phi\ge0$. Let $\omega$ be a nonnegative even smooth function supported in the unit disk, of integral one. Set $\omega_L(x)=L^2\omega(Lx)$. For $R\ge\rho$ put
\begin{equation}\label{L}
 L=\begin{cases}
 R^{1-\eta}\rho &\text{if }\rho\ge R^{1/5},\\
 R^{1+\eta}\rho &\text{if }\rho<R^{1/5}.
 \end{cases}
\end{equation}
The fixed constant $\eta\in(0,1/100)$ will be chosen in Section~\ref{smooth}. All estimates requiring $R$ large have thresholds independent of $\rho$. We state them together to clarify what the two choices of scale must accomplish.

\begin{prop}[Smoothing one factor]\label{reg}
For some absolute $\eta$ as above and $c>0$, if $h_A\in L^2$ is supported in $\calA_A$ for $A=R,\rho$, then
\begin{multline}\label{regest}
 \left|\int\phi\,(B*h_R)\left(B*h_\rho-\omega_L*B*h_\rho\right)\right|\\
 \lesssim R^{-c}\sqrt{\rho/R}\,\|h_R\|_2\|h_\rho\|_2.
\end{multline}
The two inputs may be distinct when $R=\rho$.
\end{prop}

For $X\in\calA_R$, $Y\in\calA_\rho$ write
\begin{equation}\label{kernel}
 K(X,Y)=\int\phi(x)(\omega_L*B_Y)(x)\dd B_X(x).
\end{equation}
For a pair $(t,y)$ of points order them as $(X,Y)$ by decreasing dyadic radius. Either ordering may be used in a tie, fixed measurably. Write $K_t(y)$ for the resulting expression. In particular, the smoothed center can be $t$ or $y$.

\begin{prop}[Integration in either center]\label{geom}
For every fixed $\eta\in(0,1/100)$ there are constants $C,T_*$ such that
\begin{equation}\label{Lp}
 \sup_{|t|\ge T_*}\|(K_t-C)_+\|_{L^{3/2}(\R^2)}<\infty .
\end{equation}
When $\rho<R^{1/5}$ and $R$ is large, $K(X,Y)\le C$.
\end{prop}

The positive part is essential to the formulation. The constant term lives on the whole plane. For a measurable $E$ of finite area the consequence we need is
\begin{equation}\label{uniform}
 \int_E K_t(y)\dd y\lesssim |E|+|E|^{1/3}.
\end{equation}
This follows by H\"older's inequality. The gain $|E|^{1/3}$ will be used only for tails of sets of finite area. No decay rate of their area is presumed.

\subsection{Selection of the annuli}

\begin{lem}\label{record}
If $s_A\ge0$, $\sum_A s_A<\infty$ and $\sup_A A^{1+\eps}s_A=\infty$, then there are arbitrarily large $T$ with $s_T>0$ and
\begin{equation}\label{envelope}
 \frac{s_A}{s_T}\le
 \begin{cases}
 (T/A)^{1+\eps} & A\le T,\\
 (A/T)^{1/2} & A>T.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Take a positive record radius $T_0$ for $A^{1+\eps}s_A$ and maximize $A^{-1/2}s_A$ on $A\ge T_0$. A maximum is attained since the sequence tends to zero. Call a maximizer $T$. The second line follows at once. On $T_0\le A\le T$ we get $s_A/s_T\le(A/T)^{1/2}\le1$. For $A<T_0$ use
\[
 s_A\le(T_0/A)^{1+\eps}s_{T_0}
 \le(T_0/A)^{1+\eps}(T_0/T)^{1/2}s_T .
\]
The record radii tend to infinity.
\end{proof}

\subsection{Passage to the limit}

\begin{proof}[Proof of Theorem~\ref{limit} from Propositions~\ref{reg} and \ref{geom}]
Fix $0<\varepsilon_0<c$ and take the sequence from Lemma~\ref{record} with $\eps=\varepsilon_0$. It is independent of $\phi$. We may restrict the proof to nonnegative cutoffs since a real smooth test is a difference of two such cutoffs, by adding a sufficiently large bump. Lemma~\ref{translate} integrated in $t$ against $f_T(t)/s_T$ gives \eqref{weak}.

Expand $g$ as $\sum_A B*f_A$ by monotone convergence. Each summand of the correlation is finite since on compact sets the convolution of $B$ with a bounded function of bounded support is bounded. For the pair $T,A$ use \eqref{regest}, smoothing at the smaller radius. Since $\|f_A\|_2=\sqrt{s_A}$, the sum of the errors divided by $s_T$ is bounded by a constant times
\begin{align*}
 &\sum_{A\le T} T^{-c}\sqrt{A/T}\sqrt{s_A/s_T}
   +\sum_{A>T} A^{-c}\sqrt{T/A}\sqrt{s_A/s_T}\\
 &\qquad\le
 \sum_{A\le T}T^{-c}(T/A)^{\eps/2}
    +\sum_{A>T}A^{-c}(T/A)^{1/4}=o(1).
\end{align*}
The first dyadic sum is $O(T^{-c+\eps/2})$ and the second is $O(T^{-c})$. The smoothed sum after division equals
\begin{equation}\label{smav}
 \int\frac{f_T(t)}{s_T}\left(\int_S K_t(y)\dd y\right)\dd t
\end{equation}
by Tonelli and evenness of $B$. By \eqref{uniform} this is finite for large $T$. Applying the estimates first to partial sums justifies finiteness of the original correlation and passage to the full sum.

For $M>0$, \eqref{uniform} bounds the contribution of $|y|>M$ to \eqref{smav} by a quantity tending to zero uniformly in large $T$. For $|y|\le M$ the widely separated estimate gives a constant bound for all sufficiently large $T$. On one fixed inner annulus take $u$ smooth and supported in its interior. There $L$ is constant in $y$ and tends to infinity, so
\[
 \int K_t(y)u(y)\dd y
 =\int\phi(x)(\omega_L*B*u)(x)\dd B_t(x)
 \longrightarrow\int\phi(B*u).
\]
Indeed $B*u$ is smooth, and the mollification converges uniformly on the support of $\phi$. The error is uniform in $t\in\calA_T$ by \eqref{unit}. Lemma~\ref{translate} applies to the remaining fixed test $\phi(B*u)$.

Approximate $f\ind_{\{|y|\le M\}}$ in $L^1$ separately on the finitely many annuli, whose boundaries have measure zero. The constant bound on $K_t$ controls the error on the left. On the right \eqref{unit} bounds $\int\phi\dd B_y$ uniformly. Taking the average in $t$, then letting $M\to\infty$, proves \eqref{corr}.
\end{proof}

\paragraph{A local consequence.} If $0<|S|<\infty$ and \eqref{tile} holds even just on an open set meeting $S$ in positive area, Theorem~\ref{all} implies that $S$ is essentially bounded. Indeed, otherwise use a smooth nonnegative test supported in the open set with $\int\phi f>0$ and repeat the argument at \eqref{equal}.

\section{Fourier estimates on annuli}\label{fourier}
\sectionmark{Annular estimates}

Write $Q_\lambda$ for the orthogonal Fourier projection onto $\lambda\le|\xi|<2\lambda$ for dyadic $\lambda\ge2$, with $Q_1$ covering $|\xi|<2$. Fix a smooth compactly supported $\psi$. Let $M(A,\lambda)$ be the norm from $L^2(\calA_A)$ to $L^2(\R^2)$ of
\[
 h\longmapsto Q_\lambda(\psi(B*h)).
\]
Throughout this section $\tau(n)$ denotes the divisor function when its argument is an integer in an arithmetic formula. We use $r(n)\le4\tau(n)$ and $\tau(n)\lesssim_\eps n^\eps$, recalled in Section~\ref{arith}.

\begin{prop}\label{bands}
There is an absolute $\kappa>0$ such that the following three bounds hold on their indicated, overlapping ranges.
\begin{equation}\label{bandsummary}
\begin{aligned}
 M(A,\lambda)&\lesssim_{\eps,N}
 A^\eps(1+A/\lambda)^{1/2}+ A(1+\lambda)^{-N}
 &&(1\le\lambda\le A^{100}),\\
 M(A,\lambda)&\lesssim A/\sqrt\lambda &&(\lambda\ge A),\\
 M(A,\lambda)&\lesssim A^{1-\kappa}/\sqrt\lambda
 &&(A^{1.05}\le\lambda\le A^{60}).
\end{aligned}
\end{equation}
\end{prop}

The first estimate uses the self-duality of the averaged \emph{full} lattice. The last two use cancellation on arcs of circles. For bounded $A$ we enlarge the constants. Only boundedly many circles occur on the window, and their Fourier transforms are $O((1+|\xi|)^{-1/2})$ by stationary phase. The cutoff has a rapidly decreasing transform.

\subsection{The estimate from the dual measure}

With the convention of Section~\ref{reduction}, $\widehat{\nu}=\nu$ by Poisson summation applied to each rotated copy of the unimodular square lattice and then integrated on the circle. This is an identity of tempered distributions. Subtracting the atom at the origin gives $\widehat B=\nu-1$, where the second term is Lebesgue measure. It is important to keep the atom in $\nu$ at low frequencies.

Let $\lambda$ be large and $\lambda\le A^{100}$. In the enlarged band $\lambda/2\le|\xi|\le4\lambda$ a disk of radius $1/A$ centered at $\xi$ satisfies
\begin{equation}\label{localmass}
 \nu(\{u:|u-\xi|\le 1/A\})\lesssim_\eps A^\eps\frac{1+\lambda/A}{A\lambda}.
\end{equation}
Its squared radii lie in an interval of length $O(\lambda/A)$, and its intersection with each circle has angular measure $O(1/(A\lambda))$. The divisor bound can be used with exponent as small as necessary since the squared radii are $O(A^{200})$.

For $h$ supported on $\calA_A$ multiply by a smooth cutoff equal to one there and obtained by dilation at scale $A$. On the Fourier side convolution and Cauchy--Schwarz give
\[
|\widehat h(\xi)|^2\lesssim_N
 \int A^2(1+A|\xi-u|)^{-N}|\widehat h(u)|^2\,du .
\]
For fixed $u$, cover the enlarged band by disks of radius $1/A$ and sum over distances from $u$ in multiples of $1/A$. Taking $N>4$ costs at most $C A^2$ times the maximal mass in \eqref{localmass}. This yields
\[
 \|\widehat h\|_{L^2(\nu\,;\,\lambda/2\le|\xi|\le4\lambda)}
 \lesssim_\eps A^\eps(1+A/\lambda)^{1/2}\|h\|_2.
\]
Using the unit-disk bound everywhere instead gives the global estimate $C A\|h\|_2$.

For $v\in L^2$ the other factor in the dual pairing is the transform of $\overline\psi Q_\lambda v$. Its $L^2(\nu)$ norm is $O(\|v\|_2)$, by the same convolution argument at scale one. Off the enlarged band the convolution kernel may be restricted to distances at least $c\lambda$, saving any power of $1+\lambda$. Pair the two factors against $\nu$ on the band and its complement separately. The Lebesgue term is bounded by Plancherel. For bounded frequencies use the global estimate and the second summand of the first line of \eqref{bandsummary}. This proves that line. The distributional pairing may first be taken for smooth inputs and tests. Approximation is legitimate because on compact windows only a finite measure enters the convolution for each fixed $A$.

\subsection{Localization of the physical measure}

Partition the input into disjoint unit boxes centered at $z$, and let $h_z$ be the part of $h$ in one box. Take $\psi_0$ smooth and equal to one on a fixed disk containing $\supp\psi+[-1,1]^2$, with compact support in a slightly larger disk. On the window,
\[
 B*h_z=\mu_z*h_z,\qquad \mu_z=\psi_0(\,\cdot+z)B.
\]
We have $\|\mu_z\|_{\rm TV}\lesssim1$ by \eqref{unit}. There are $O(A^2)$ boxes, so $\|\sum_z\mu_z*h_z\|_2\lesssim A\|h\|_2$. The contribution to $Q_\lambda$ after multiplication by $\psi$ from outside the enlarged frequency band is consequently $O_N(A\lambda^{-N}\|h\|_2)$. On the enlarged band use
\begin{equation}\label{boxes}
 \left|\sum_z\widehat\mu_z(\xi)\widehat h_z(\xi)\right|^2
 \le \sum_z|\widehat\mu_z(\xi)|^2\sum_z|\widehat h_z(\xi)|^2 .
\end{equation}
The integral of the last sum equals $\|h\|_2^2$. We estimate the first sum uniformly in $\xi$.

Put $s=|\xi|\gtrsim A$ and let $d_z$ be the distance of $z$ to $\R\xi$. Each contributing circle has radius $r\asymp A$ with $|r-|z||\lesssim1$. The sum of its multiplicities over this annulus is $O(A)$ by the unit-square argument. On one circle, rescaling the angular variable by $A$ gives a bounded interval, smooth amplitude with bounded derivatives and a measure factor $O(1/A)$. When $d_z$ exceeds a sufficiently large fixed constant the absolute first derivative of the phase is $\gtrsim s d_z/A$. Derivatives of orders at least two are $O_j(s/A)$. Repeated integration by parts then gives
\[
 |\widehat\mu_z(\xi)|\lesssim_N (s d_z/A)^{-N}.
\]
For bounded $d_z$ the second derivative has size comparable to $s/A$ and constant sign on the relevant arc for large $A$. The integral form of the second derivative estimate gives $|\widehat\mu_z|\lesssim(A/s)^{1/2}$. Each strip $j\le d_z<j+1$ contains $O(A)$ boxes. Hence the sum of squares is $O(A^2/s)$, which proves the second line of \eqref{bandsummary}.

\subsection{The leading term on a stationary arc}

In the range $A^{1.04}\le s\le A^{61}$ we improve the bound for bounded $d_z$. Use the angular coordinate $u/A$ measured from a stationary direction $\pm\xi/s$. After extraction of the constant phase the phase divided by $s/A$ is, up to sign and a factor $2\pi$,
\[
 r A\big(\cos(u/A)-1\big).
\]
Its second derivative at zero is $-r/A$, uniformly separated from zero. On a fixed bounded interval around zero the higher derivatives are uniformly bounded and the stationary point is unique. We can take this interval large enough to contain the support on the corresponding arc, also when the amplitude vanishes at the stationary point. The one-dimensional stationary phase expansion \cite[Theorem 7.7.5]{Hormander} gives, after summing the errors over radii, an error $O((A/s)^{3/2})$. The leading terms are bounded constant multiples of
\[
(As)^{-1/2}\sum_{\ell\in\mathbb Z^2} e^{\pm 2\pi i s|\ell|} W(|\ell|),
\]
where $W$ is supported on $||\ell|-|z||\lesssim1$ with uniformly bounded variation and supremum. The leading amplitude includes the smooth factor $(A/|\ell|)^{1/2}$ and the bump evaluated at the stationary point. The error is uniform since the stationary phase parameter is $s/A$ and the rescaled amplitudes and phase derivatives are uniformly bounded near the stationary point. The other boxes give arbitrary power savings by integration by parts.

For example the weight, up to a constant, is
\[
 W(r)=(A/r)^{1/2}\psi_0(z\pm r\xi/s)
\]
in the stationary direction under consideration. Its variation is uniformly bounded by the support and derivative bounds. Summing over all integer vectors in \eqref{comb} absorbs the multiplicities exactly.

\section{Cancellation in a thin annulus}\label{smooth}
\sectionmark{Cancellation and smoothing}

\begin{lem}\label{annular}
Let $W$ have supremum and total variation at most a fixed constant and be supported in an interval of bounded length in $[A/2,3A]$. There is a $\kappa_1>0$ such that uniformly for $A^{1.04}\le s\le A^{61}$,
\[
 \left|\sum_{v\in\Z^2} W(|v|)e^{2\pi i s|v|}\right|
 \lesssim A^{1-\kappa_1}.
\]
\end{lem}

\begin{proof}
Put $\tau=\log_A s$. Choose an even integer $l\ge4$ and $0<\alpha<1/4$ with
\begin{equation}\label{margins}
l(1-2\alpha)<1+\tau<l(1-\alpha).
\end{equation}
For each $l$ the union of the open intervals in \eqref{margins} as $\alpha$ varies is $(l/2,l)$. The intervals for successive even $l$ overlap. Compactness of $2.04\le1+\tau\le62$ gives a finite list of pairs $(l,\alpha)$ and a uniform positive margin in both inequalities.

Divide the circle of directions into $O(A^{2\alpha})$ disjoint sectors of width at most $A^{-2\alpha}$. For each sector choose a primitive integer vector $q$ of length $O(A^\alpha)$ satisfying
\begin{equation}\label{tangent}
 |q\cdot u|\lesssim A^{-\alpha}
\end{equation}
for every unit direction $u$ in the sector. To do so, apply Dirichlet approximation with denominator bound $\lfloor A^\alpha\rfloor$ to the ratio of the smaller coordinate of the central direction to the larger one in absolute value. Use the resulting linear form as $q$, dividing by the common divisor of its components. Moving to any other direction in the sector costs $O(|q|A^{-2\alpha})$.

Fix $\delta_1>0$ small relative to the margins, independent of $s,A$. The sectors for which $|q|<A^{\alpha-\delta_1}$ contain in total
\[
 O\big(A^{1-\delta_1}+A^{2\alpha}\big)
\]
points in the annulus. Indeed for a fixed $q$ all such directions lie in two angular intervals of length $O(A^{-\alpha}/|q|)$. Thickening the two portions of annulus by unit squares costs area $O(1+A^{1-\alpha}/|q|)$. Sum over the short vectors, using $\sum_{0<|q|\le D}1/|q|=O(D)$.

In a remaining sector use lattice lines parallel to $q$. Primitivity gives spacing $1/|q|$ and step $q$ on each line. The orthogonal projection onto the normal to these lines has length at most
\[
 C\left(1+A^{1-2\alpha}A^{-\alpha}/|q|+A^{1-4\alpha}\right).
\]
Here the first term is the radial width. The central tangent has projected unit length at most $C A^{-\alpha}/|q|$ by \eqref{tangent}, and the quadratic error along the arc is bounded by its sagitta. Multiplying by $|q|$ and adding one gives $O(A^{1-3\alpha})$ lines per sector since $\alpha<1/4$.

Each line cuts the sector of the annulus in boundedly many intervals. Split these into segments of at most $\lfloor A^\alpha\rfloor$ lattice points. The line count over all sectors is $O(A^{1-\alpha})$, and the total number of points is $O(A)$. Thus there are $O(A^{1-\alpha})$ segments. Segments of fewer than $A^{\alpha-\delta_1}$ terms cost $O(A^{1-\delta_1})$ together.

For a remaining segment with $N$ terms the phase $F(u)=s|v+u q|$ satisfies
\[
 |F^{(l)}(u)|\asymp_l s|q|^l A^{1-l}.
\]
Indeed after factoring out the length at a given point the Taylor expansion is that of $(1+2a x+x^2)^{1/2}$, with $a$ the cosine of the angle with $q$. By \eqref{tangent} this tends uniformly to zero. The even coefficient of order $l$ at $a=0$ is nonzero. The upper exponent in base $A$ is $1+\tau-l(1-\alpha)<0$. For the lower bound multiply by $N^l$ to get exponent at least
\[
 1+\tau-l(1-2\alpha)-2l\delta_1>0
\]
after reducing $\delta_1$. Consequently the derivative lies, with fixed margins, between $N^{-l+\epsilon}$ and $N^{-\epsilon}$ for a fixed $\epsilon>0$. The derivative test in Appendix~\ref{vdc} gives a power saving. For partial sums use the same estimates on all subsegments of length at least $A^{\alpha-\delta_1}$ and the trivial bound on shorter ones. Since the radius is monotone on at most two pieces of a line, partial summation costs only a bounded factor. The resulting bound per segment is $O(A^{\alpha-c_1})$ for some uniform $c_1>0$. The segment count finishes the proof.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{bands}]
The lemma saves $A^{\kappa_1}$ over the trivial leading term. The stationary phase error gains $A/s\le A^{-0.04}$ relative to $(A/s)^{1/2}$. The other strips contribute an arbitrarily small power of $A^{-1}$ by increasing the number of integrations by parts. Inserting these estimates into \eqref{boxes} gives the third line of \eqref{bandsummary}, since on the enlarged band of that line $A^{1.04}\le s\le A^{61}$ for large $A$.
\end{proof}

\subsection{Summing the bands}

\begin{proof}[Proof of Proposition~\ref{reg}]
Let $\chi$ be smooth, compactly supported and one on a neighborhood of $\supp\phi$. For $L$ large we may replace $B*h_\rho$ by $\chi(B*h_\rho)$ in both terms of the difference in \eqref{regest}. The unchanged factor is localized by $\phi$. The multiplier on the second factor obeys
\[
 |1-\widehat\omega(\xi/L)|\lesssim\min(1,|\xi|^2/L^2)
\]
by evenness and normalization. Plancherel on the disjoint symmetric bands therefore bounds the operator norm by
\[
 C\sum_\lambda M(R,\lambda)M(\rho,\lambda)
 \min(1,\lambda^2/L^2),
\]
with the respective cutoffs understood. The second line of \eqref{bandsummary} extends below $A$ by the first line with $\eps<1/2$.

For $\lambda\le R$ take the first estimate at $R$ and the second at $\rho$. The sum is bounded by
\[
 C_\eps\left(R^{\eps+3/2}\rho/L^2+R\rho/L^2\right).
\]
Dividing the first term by $\sqrt{\rho/R}$ gives $R^{\eps+2\eta}\rho^{-3/2}$ for $\rho\ge R^{1/5}$ and $R^{\eps-2\eta}\rho^{-3/2}$ otherwise. Both save a power when $\eps$ is small.

For $R\le\lambda\le R^6$ the same two estimates sum to $O(R^\eps\rho/\sqrt L)$ by splitting the geometric series at $L$. In the widely separated case the ratio to $\sqrt{\rho/R}$ is $O(R^{\eps-\eta/2})$. For $\rho\ge R^{1/5}$ it would be $O(R^{\eps+\eta/2})$. Here the bands below $R^{1.1}$ gain $(R^{1.1}/L)^{3/2}$, and on the bands above we may use the third line at $\rho$ since
\[
 \rho^{1.05}\le R^{1.1},\qquad R^6\le\rho^{60}.
\]
This gains $\rho^{-\kappa}\le R^{-\kappa/5}$. Finally the second estimates for $\lambda>R^6$ cost $O(R\rho/R^6)$. Choose $0<\eta<\min(1/100,\kappa/10)$, then $0<\eps<\eta/10$. All ratios save a fixed power of $R$, as required.
\end{proof}

\section{Two squares on progressions}\label{arith}
\sectionmark{Progression estimates}

The remainder of the proof concerns Proposition~\ref{geom}. The kernel counts pairs of integer squared radii. On thin regions these radii can be linked by an equation $bm-an=k$. An upper bound with a factor $R^\eps$ everywhere would grow with the radius even after the integration in \eqref{uniform}. We isolate a weight whose large values can be integrated.

For $n\ge1$ the sum of two squares formula gives
\begin{equation}\label{jacobi}
 r(n)=4\sum_{j\mid n}\chi_4(j),
\end{equation}
where $\chi_4$ is the nonprincipal character modulo four. Recall that a split prime is $1\bmod 4$ and an inert prime is $3\bmod 4$. In the Gaussian integers a split prime contributes $v_p(n)+1$ choices, an inert prime requires even exponent, and the prime above two gives a unique choice up to units. The four units give the factor four. See \cite{Grosswald,HW}. We repeatedly use $\tau(n)\lesssim_\eps n^\eps$, which follows by bounding $e+1$ by $p^{e\eps}$ for sufficiently large primes and allowing a constant at each of the finitely many smaller ones.

\subsection{The weight and the bound}

For coprime nonzero integers $a,b$ with $b>0$, put $P=|ab|$. For $k\ne0$ let $\sigma(k)=\prod_{p\mid k}(1+C/p)$, where $C$ is a sufficiently large absolute constant. Define
\begin{equation}\label{weight}
\begin{aligned}
 F_P(k)={}&\sigma(k)\prod_{p\mid P}\left(1-\frac{\chi_4(p)}p\right)\\
 &{}\times\prod_{\substack{p\mid P\\ p\ \mathrm{split}}}
 (1+\min(v_p(P),v_p(k)))
 \prod_{\substack{p\mid P,\ p\parallel k\\ p\ \mathrm{inert}}}p^{-1}.
\end{aligned}
\end{equation}
Here $v_p(k)$ means $v_p(|k|)$ and $p\parallel k$ means $v_p(k)=1$.

\begin{prop}\label{arithprop}
For fixed $\xi>0$, consider pairs $1\le n,m\le R^{10}$ on $bm-an=k\ne0$ in a progression of $N\ge R^\xi$ consecutive terms with step $(b,a)$, all in the stated range, where $|a|,b\le R^{10}$. Uniformly in these parameters,
\begin{equation}\label{twosum}
\sum r(n)r(m)\lesssim_\xi N F_P(k)+N R^{-\xi/8}.
\end{equation}
Also $\sum r(n)\lesssim_\xi N$ on intervals of $N$ integers in $[1,R^{10}]$.
\end{prop}

The sieve argument is related to the short-interval method of Nair and Tenenbaum \cite{NT} and the discriminant-uniform estimates of Henriot \cite{Hen,Err}. We supply the argument since the dependence on the coefficients in \eqref{weight}, including the gain from inert primes, will be important even for averages over very few $k$.

\subsection{A bound for primitive linear forms}

Use one or two integer linear forms $L_i(u)$ with nonzero slope coprime to the constant term. They take values between one and $R^{10}$ on an integer interval of length $X\ge R^{\xi/2}$. A majorant of $r(n)/4$ is the multiplicative function with $g(1)=1$ and, for $e\ge1$,
\[
g(p^e)=\begin{cases}e+1&p\text{ split},\\0&p\text{ inert and }e=1,\\1&\text{otherwise}.\end{cases}
\]
For either form independently we may replace the inert-prime rule at any selected primes by $g_i(p^e)=1$ for all $e$. With these choices set
\[
E_p=\mathbb E_{u\in\mathbb Z_p}\prod_i g_i(p^{v_p(L_i(u))}),
\]
where the expectation uses Haar probability on $\Z_p$. Equivalently, probabilities of finite valuations are densities of residue classes. A primitive form has at most one root modulo each prime power. In particular there is no mass at infinite valuation.

\begin{lem}\label{primitive}
Uniformly in the two forms and the selected modifications,
\begin{equation}\label{sieveprod}
\sum_u\prod_i g_i(L_i(u))\lesssim_\xi X\prod_{p\le R}E_p.
\end{equation}
\end{lem}

\begin{proof}
The upper-bound sieve we use says that on an interval of length $X'$ the number avoiding $\omega_p\le2$ specified classes at primes $p\le z$ is at most
\[
 C X'\prod_{p\le z}(1-\omega_p/p),\qquad z\le (X')^{c_0},
\]
with absolute $c_0>0$. A proof is given in Appendix~\ref{selberg}. It applies on a progression after reparametrizing, provided the sieving primes are coprime to its step.

\paragraph{Stopping the factorization.}
Write $V=\prod_i L_i(u)$, $Z=R^\theta$ and $z=Z^{1/10}$, choosing $\theta>0$ sufficiently small that $4\theta<\xi/4$ and $\theta/10<c_0\xi/5$. We may also take $\theta<1$. Except on $O(XZ^{-1/4})$ inputs, every $p\le z$ satisfies $p^{v_p(V)}\le Z$. Indeed otherwise a form is divisible by the least power of $p$ exceeding $Z^{1/2}$. Each such power costs at most $XZ^{-1/2}+1$ inputs, and there are at most $2z$ choices. The discarded weighted sum is $O(XZ^{-1/4}R^{o(1)})$. It is harmless since $E_2=1$ and $E_p\ge1-2/p$ at odd primes, giving a lower bound by an inverse power of $2+\log R$ for the product in \eqref{sieveprod}.

Process the primes dividing $V$ up to $z$ in increasing order, taking whole prime powers. Stop on first exceeding $Z$, at a prime $p_*$, or finish without crossing. Let $d_i$ be the accumulated factor of $L_i$ and $A=\prod_i d_i$. We have $A\le Z^2$, even in the crossing case.

\paragraph{Residue densities.}
For a fixed tuple $(d_i)$ the valuations at $p\mid A$ are prescribed for \emph{every} form, including any zeros among the valuations. A modulus imposing them is
\[
 M=\prod_{p\mid A}p^{1+\max_i v_p(d_i)}
 \le A^2\le Z^4 .
\]
The number of admissible classes divided by $M$ is the product of the exact local probabilities, by the Chinese remainder theorem. On each such class the new interval has length comparable to $X/M\ge R^{\xi/4}$. At other primes up to the stopping point we must exclude the roots of $V$. The sieve costs at most a constant times the interval length times the product of the probabilities of zero valuation at these primes. This bound is uniform in the class and in $M$.

In the absence of a crossing, every remaining prime is larger than $z$. Since $V\le R^{20}$, the total number of such factors counted with multiplicity is bounded in terms of $\theta$. Their weight is bounded using $e+1\le2^e$. Sum the nonnegative contributions of the tuples, dropping the restriction on the accumulated product. We get $O_\xi(X\prod_{p\le z} E_p)$. This is sufficient because $E_p=1+O(1/p)$ uniformly and $\log R/\log z$ is fixed. For the local upper estimate use
\begin{equation}\label{valtail}
 \Pr(v_p(V)\ge j)\le2p^{-\lceil j/2\rceil}
\end{equation}
and the bound $(j+1)^2$ for the weight at valuation $j$. Probabilities here refer to Haar measure on the local parameter space.

\paragraph{Crossing a threshold.}
Group crossings by $\sqrt y<p_*\le y$, with $y=z^{2^{-j}}$, $j\ge0$. The omitted factors now have weight at most $\exp(C_1\log R/\log y)$ for an absolute $C_1$. Keep the exact conditions at $p\mid A$ and sieve the remaining primes only up to $\sqrt y$. A tuple determines its largest prime and hence its crossing prime. Thus there is no additional summation over choices of $p_*$ when we majorize by a product over $p\le y$.

Take $K$ fixed with $K\theta>C_1+1$ and first suppose $y\ge e^{8K}$. Multiply by $(A/Z)^s\ge1$ with $s=K/\log y$. In the local sum the tilt replaces $E_p$ by
\[
 E_p(s)=\E\left[p^{s v_p(V)}
            \prod_i g_i(p^{v_p(L_i)})\right].
\]
For $\sqrt y<p\le y$ we may also have counted the case $p\nmid A$ with weight one instead of the probability of zero valuation. This adds at most $2/p$ to that local sum. The product of these extra costs is bounded, since $\sum_{\sqrt y<p\le y}1/p=O(1)$ and the $E_p$ are bounded away from zero.

For $0\le s\le1/8$ the terms with $v_p(V)\ge3$ after tilting cost $O(p^{-3/2})$ by \eqref{valtail}. The first two valuations change the expectation by at most $C_K s(\log p)/p$ since $p^{2s}\le e^{2K}$. The sum of these changes is bounded by Chebyshev's prime estimate and partial summation. Hence $\prod_{p\le y}E_p(s)\lesssim_K\prod_{p\le y}E_p$. Extending the latter to $R$ costs at most $(1+\log R/\log y)^{O(1)}$ up to a constant. Including $Z^{-s}$, the ratio of the bound for this group to the right side of \eqref{sieveprod} is at most
\[
 C_K (1+\log R/\log y)^{C_2}
 \exp\left(-(K\theta-C_1)\frac{\log R}{\log y}\right).
\]
Since $\log R/\log y=2^j(10/\theta)$, this is summable. For $y<e^{8K}$ a crossing requires a factor of one form at one of the bounded primes exceeding $Z^{c_K}$ for some $c_K>0$. Counting its least sufficient power and using the divisor bound again gives a power saving over $X$. This proves the lemma.
\end{proof}

\subsection{Contents and the inert-prime gain}

\begin{proof}[Proof of Proposition~\ref{arithprop}]
Write $n=n_0+bu$, $m=m_0+au$. The contents of these forms are $\gcd(k,b)$ and $\gcd(k,a)$ respectively. If $p$ is inert, $p\mid a$ and $p\parallel k$, then $p\mid m$. For a nonzero contribution to $r(m)$ we must have $p^2\mid m$. This is impossible if $p^2\mid a$, by the equation for $k$. Otherwise $m_0/p+(a/p)u$ has a unique root modulo $p$. The case $p\mid b$ is the same with $n$ in place of $m$. Let
\[
 d=\prod_{\substack{p\mid P,\ p\parallel k\\ p\ \mathrm{inert}}}p.
\]
The surviving $u$ lie in a single residue class modulo $d$. If $d>R^{\xi/4}$ the bound $(N/d+1)R^{o(1)}$ is absorbed by the second term in \eqref{twosum}.

Otherwise the new interval has length comparable to $N/d$ and at least $R^{\xi/2}$ for large $R$. Divide the two new forms by their contents. No split-prime content changes in passing to this progression. At a split prime the inequality $e+f+1\le(e+1)(f+1)$ bounds the cost of the removed content by the corresponding factor in \eqref{weight}. At inert content primes use the permitted modification of $g_i$. This is necessary because removing an odd power might otherwise introduce a zero in the majorant. Apply Lemma~\ref{primitive}.

At an odd prime $p\nmid kP$ there are two distinct simple roots modulo $p$. At $p\mid P$, $p\nmid k$ there is just one, since the other slope vanishes and the constant term is a unit. The progression restriction and content divisions are by units at these primes. The contribution of valuations at least two at a simple root is $O(p^{-2})$. Thus in the two cases respectively
\[
 E_p=1+2\chi_4(p)/p+O(p^{-2}),\qquad
 E_p=1+\chi_4(p)/p+O(p^{-2}).
\]
For other odd primes use $1+O(1/p)$. The product of the baseline factors $(1+\chi_4(p)/p)^2$ is bounded above and below by positive constants by Appendix~\ref{prime}. The ratio in the one-root case is $1-\chi_4(p)/p+O(p^{-2})$. For $p\mid k$ the extra factor $1+C/p$ absorbs all changes including division by $1-\chi_4(p)/p$ when necessary. Extending factors from $p\le R$ to all divisors of $P$ costs a bounded factor since $P\le R^{20}$. The length contributes $1/d$. This proves \eqref{twosum}. For the single form $u$ the one-root estimate holds at every odd prime, giving the last assertion.
\end{proof}

\section{Short averages of the arithmetic weight}\label{averages}
\sectionmark{Short averages}

The short intervals of offsets in the geometry may be far from zero. We need to separate their length from their location. Put $V_P(k)=F_P(k)/\sigma(k)$ and write
\[
\sigma(k)=\sum_{j\mid |k|}\frac{\mu^2(j) C^{\omega(j)}}{j},\qquad
 D(k)=\sum_{j\mid |k|}\frac{\mu^2(j) C^{\omega(j)}}{\sqrt j},
\]
Here $\omega(j)$ counts distinct prime factors and $\mu$ is the M\"obius function. The use of $\omega$ on integers in this section is separate from the mollifier.

\begin{lem}\label{av}
Fix $A_0>0$. If $H\ge1$, $P\le(2H)^{A_0}$ and $I$ is an interval of length $O(H)$, then
\begin{equation}\label{weightavg}
\frac1H\sum_{0\ne k\in I} F_P(k)
 \lesssim_{A_0} 1+H^{-1/3}\frac1H\sum_{0\ne k\in I} D(k).
\end{equation}
In particular if $H\ge R^\delta$ for fixed $\delta>0$ and $P,|k|\le R^{20}$ for the terms under consideration, the left side is bounded uniformly.
\end{lem}
\begin{proof}
Write $V_P$ as the constant first product over $p\mid P$ in \eqref{weight} times a divisor sum over divisors of $P^2$. Indeed at a split prime with $v_p(P)=e$ use $\sum_{j=0}^e\ind_{p^j\mid k}$. At an inert prime use
\[
 1-(1-1/p)\ind_{p\mid k}+(1-1/p)\ind_{p^2\mid k}.
\]
The coefficients have absolute value at most one, and the prefactor and number of terms are $O_\eps(P^\eps)$.

For $j\le H$ in $\sigma$ expand $V_P$ and replace each count of nonzero multiples of $[j,d]$ by $|I|/[j,d]+O(1)$, where $d\mid P^2$. Since $\sum_{j\le H}\mu^2(j)C^{\omega(j)}/j\lesssim (1+\log(2H))^{O_C(1)}$, the normalized error is $H^{-1}(2H)^{o(1)}$. In the main term first recombine the \emph{signed} coefficients of the divisor sum for $V_P$. The resulting mean of $V_P(k)\ind_{j\mid k}$ is nonnegative. Thus we can extend the nonnegative $j$-sum to infinity. The resulting mean factors into local expectations by the Chinese remainder theorem, or by taking increasing finite prime products.

At a split prime dividing $P$ the mean of $1+\min(e,v_p(k))$ is $1+1/p+O(p^{-2})$. At an inert prime dividing $P$ the mean of the displayed expression is $1-1/p+O(p^{-2})$. These cancel the linear terms of the prefactor. Including $1+(C/p)\ind_{p\mid k}$ changes the mean by $O_C(p^{-2})$, also at split primes since the expected split weight on $p\mid k$, with that indicator included, is $O(1/p)$. Thus all local means are $1+O_C(p^{-2})$ and their product is bounded. The terms $j>H$ cost at most $H^{-1/2}D(k)$ before multiplication by $V_P(k)\lesssim_{A_0} H^{1/6}$. This proves \eqref{weightavg}. The last assertion follows from $D(k)\le R^{o(1)}$, by bounding $(1+C)^{\omega(k)}$ by a fixed power of $\tau(|k|)$.
\end{proof}

\begin{lem}\label{mom}
Let $M\ge1$. On any interval of length at most $C_0 M$ whose nonzero integers satisfy $|k|\le (2M)^{A_0}$, the sums of $D(k)^q$ and $\sigma(k)^q$ over nonzero integers are $O_{q,A_0,C_0}(M)$ for each fixed positive integer $q$.
\end{lem}
\begin{proof}
The divisor expansion of $D(k)^q=\prod_{p\mid k}(1+C/\sqrt p)^q$ has coefficients at most $\mu^2(j)C_q^{\omega(j)}/\sqrt j$. For $j\le M$ count multiples by $O(M/j)$ and use convergence of $\prod_p(1+C_q p^{-3/2})$. For $j>M$ the contribution at each $k$ is at most $M^{-1/2}(2M)^{o(1)}$ by the divisor bound. Finally $\sigma(k)\le D(k)$.
\end{proof}

\section{Circle pairs and the choice of progression}\label{circles}
\sectionmark{Circle pairs}

We prove Proposition~\ref{geom} in this and the next two sections. Constants may depend on the fixed support disk of $\phi$. For ease of reference the variables used in the estimates are collected below.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$X,Y$ & centers, ordered by dyadic radii $R\ge\rho$\\
$x$ & point in the fixed integration disk\\
$n,m$ & integer squared radii about $X,Y$\\
$w$ & $\rho/L$, the smoothing width in squared radius\\
$D_0,v$ & center distance and distance of $x$ to the line of centers\\
$\alpha,\beta$ & parallel coefficient and transverse coordinate of $Y$\\
$G,U$ & $|1-\alpha|+|\beta|$ and $RG$\\
$a,b$ & coprime slope parameters, $b>0$\\
$H$ & $bG+R|b\alpha-a|$, controlling the range of offsets\\
$k$ & $bm-an$, the integer offset\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reduction to a strip on one circle}
All integrals are over a fixed disk $|x|\le B_0$, and we may enlarge this disk by fixed factors in upper bounds. Write
\[
n(x)=|X-x|^2,\quad m(x)=|Y-x|^2,\quad w=\rho/L .
\]
The support of the smoothing about $x$ has radius $1/L$. If a circle of positive squared radius $m$ meets this disk, then $\sqrt m\asymp\rho$. For bounded $\rho$ the lower bound uses $m\ge1$. It follows that $|m(x)-m|\lesssim\rho/L$. The length of circle inside the smoothing disk is $O(1/L)$, while its measure in \eqref{comb} per unit arclength is $r(m)/(2\pi\sqrt m)$. Since the mollifier has supremum $O(L^2)$,
\[
 (\omega_L*B_Y)(x)\lesssim
 \sum_{m\ge1}r(m)w^{-1}\ind_{\{|m(x)-m|\le C_0w\}} .
\]
Consequently $K(X,Y)\lesssim\sum_{n,m\ge1}r(n)r(m)J_{nm}$, where
\begin{equation}\label{strip}
J_{nm}=\frac1w\int_{|x|\le B_0}\delta(n(x)-n)\,1_{\{|m(x)-m|\le C_0w\}}\,dx.
\end{equation}
We always have $n\asymp R^2$ in a range of length $O(R)$, and $m\asymp\rho^2$ in a range of length $O(\rho)$.

On a circle of squared radius $n$ the first measure in \eqref{strip} is arclength divided by $2\sqrt n$. Write $v$ for the distance from $x$ to the line $XY$ when $X\ne Y$ and $D_0=|X-Y|$. The absolute derivative of $m(x)$ in arclength along that circle is
\begin{equation}\label{arcder}
 \frac{2D_0v}{\sqrt n}.
\end{equation}
Indeed the area of the parallelogram on $X-x,Y-x$ is $D_0v$. The symmetric formula holds on a circle about $Y$. All subdivisions of one circle below by a disk and a band of distances from a line have boundedly many arcs. Splitting further at extrema costs only a constant.

\subsection{Widely separated scales}

Suppose $\rho<R^{1/5}$, so $w=R^{-1-\eta}$. For a fixed $m$ use polar coordinates about $Y$ on the band $m(x)=s$ with $|s-m|\le C_0w$, writing $D_0=|X-Y|\asymp R$. Let $v$ be distance to the line $XY$. Split into dyadic ranges $v\asymp\gamma$ up to $O(\rho)$, with a final range $v\le\gamma_0=\sqrt w$. On a circle about $Y$, the absolute derivative of $n(x)$ in arclength is $2D_0 v/\sqrt s$. The available arclength is $O(\min(1,\gamma))$ on boundedly many arcs. For $\gamma\ge\gamma_0$ this gives
\[
J_{nm,\gamma}\lesssim 1/(R\gamma),\qquad
 \#\{\text{possible }n\}\ \lesssim 1+(R/\rho)\gamma\min(1,\gamma)
\]
with the possible integers in a bounded number of intervals of that total length up to constants. For $\gamma\le1$ the difference from the nearer extremal value is $2D_0(\sqrt s-\sqrt{s-v^2})\lesssim R\gamma^2/\rho$. Use the tangent values $(D_0\pm\sqrt s)^2$, which vary by $O(Rw/\rho)$ over the band, to see the range assertion. For $\gamma\ge1$ radially projecting onto $s=m$ changes $n(x)$ by $O(Rw/\rho)$ and enlarges the disk by a bounded amount. Only boundedly many dyadic ranges above 1 meet the disk, since $v$ varies by $O(1)$ there. On the final range the tangent values give $O(1+Rw/\rho)=O(1)$ integers, and $J_{nm,\mathrm{final}}\lesssim 1/(R\sqrt w)$ directly from the $n$-circle, on which the portion with $v\le\gamma_0$ has length $O(\gamma_0)$.

To justify using polar coordinates about $Y$ with a measure supported on the other circle, on any arc with $v>0$ the map $x\mapsto(n(x),m(x))$ has absolute Jacobian $4D_0v$. Change variables there and sum over at most two inverse images. Thus integration in $s=m(x)$ costs a factor $O(w)$, and the bound on $J_{nm,\gamma}$ follows even at a boundary of the disk by enlarging the disk. The final range instead uses the original measure on the $n$-circle and needs no inverse Jacobian.

For $\gamma\ge R^{-1/10}$ the interval length parameter $(R/\rho)\gamma\min(1,\gamma)$ is at least a fixed multiple of $R^{3/5}$. Cover the possible integers by a bounded number of intervals of this length up to a fixed factor. The one-variable assertion of Proposition~\ref{arithprop} gives a contribution to $\sum_n r(n)J_{nm,\gamma}$ of $O(\min(1,\gamma)/\rho)$. For smaller $\gamma$ use the divisor bound and sum the geometric series for each $m$, including the final range. This gives
\[
\sum_{\gamma<R^{-1/10}}\sum_n r(n)J_{nm,\gamma}\lesssim R^{o(1)}\left(R^{-1/10}/\rho+1/(R\sqrt w)\right)=o(1/\rho)
\]
since $\rho\le R^{1/5}$ and $R\sqrt w=R^{(1-\eta)/2}$. Summing with $\sum_m r(m)\lesssim\rho$ gives the required bound. This last sum counts lattice points in an annulus of bounded radial width, so the bound also holds for $\rho$ smaller than any fixed power of $R$.

\subsection{A transverse case and a rational approximation}

Assume $\rho\ge R^{1/5}$, hence $w=R^{-1+\eta}$. Write $Y=\alpha X+\beta e$, $e$ a unit vector perpendicular to $X$, and put
\[
G=|1-\alpha|+|\beta|,\qquad U=RG .
\]
If $G\ge R^{1/50}$, then $|\beta|\asymp G$. On each $n$-circle in the disk the range of $m(x)$ is contained in intervals of total length $O(G)$, and its derivative in arclength has size $\asymp G$. Indeed
$m(x)=|Y|^2+\alpha(n(x)-|X|^2)-2\beta e\cdot x+(1-\alpha)|x|^2$.
Thus $J_{nm}\lesssim1/U$ and two applications of the one-variable bound suffice.

On the $n$-circle the unit tangent has component of absolute value $1+O(R^{-2})$ along $e$, since $x$ stays bounded. The term $(1-\alpha)|x|^2$ has derivative $O_{B_0}(|1-\alpha|)$. This also proves the derivative comparison when $|\beta|\ge C_2|1-\alpha|$ and $G>0$ with a sufficiently large fixed $C_2$. In the present large-$G$ case the sum over $m$ costs $O(G)$ for each $n$, and the sum over $n$ costs $O(R)$. These cancel the factor $1/U$.

Now $G<R^{1/50}$. Fix $\delta=\eta/1000$. If $U\le R^\delta$, choose $a=b=1$. Otherwise Dirichlet approximation gives coprime $a,b$ with
\[
1\le b\le \sqrt{R/G},\qquad
 H=bG+R|b\alpha-a|\lesssim\sqrt U .
\]
This choice can still give $a=b=1$, for instance if $\alpha=1$. Always set $H=bG+R|b\alpha-a|$, using $H\asymp |X-Y|$ when $a=b=1$. Put
\[
Q(x)=bm(x)-an(x),\qquad c_*=Q(0).
\]
The size $|bY-aX|+|b-a|$ is comparable to $H$. Indeed the two components of $bY-aX$ have sizes $|b\alpha-a||X|$ and $b|\beta|$, while the difference between $b|1-\alpha|$ and $|b-a|$ is at most $|b\alpha-a|$. Hence the integer $k=bm-an$ must satisfy
\begin{equation}\label{offsets}
|k-c_*|\lesssim H+bw,\qquad |Q(x)-k|\le C_0bw.
\end{equation}

The choice may be made measurably by selecting the first qualifying pair in a fixed enumeration. The approximation uses the integer part of $\sqrt{R/G}$ as the denominator bound, which loses at most a constant in $R|b\alpha-a|$. We make no sign assumption on $a$. In particular $Y$ can lie on the opposite side of the window from $X$.

\subsection{Why two widths occur}

When $a\ne b$, $H\gtrsim1$. For $U>R^\delta$ with large $H$ or $b$ it is convenient to reduce the thickness without disturbing the integer progression. In \eqref{strip} the smoothed radial condition can be covered by intervals of any smaller width $w'$, with their normalized average as majorant, centered at $m+s$ for a common real parameter $|s|\le 2C_0w$. In other words
\[
\frac1w 1_{|u-m|\le C_0w}
 \lesssim \frac1w\int_{|s|\le 2C_0w}\frac{1_{|u-m-s|\le C_0w'}}{w'}\,ds.
\]
When $U>R^\delta$ and either $H\ge R^{\delta/10}$ or $b>R^{10\delta}$, take $w'=R^{-1+\delta/2}$ and work uniformly in $s$. Then \eqref{offsets} reads $|k-(c_*-bs)|\lesssim H+bw'$, $|Q(x)-(k+bs)|\le C_0bw'$, with $bw'=o(H)$ since $w'/G=R^{\delta/2}/U\le R^{-\delta/2}$. Elsewhere retain the original width.

In the next section $s$ is fixed in this averaging interval. We use the notation $J_{nm}$ there for the expression with $w'$ in the normalization and $|m(x)-m-s|\le C_0w'$ in the indicator. The original sum is bounded by a constant times the average of these sums. All estimates are uniform in $s$, and the exceptional regions will be independent of $s$. It would be incorrect simply to replace $w$ by $w'$ in the original pointwise majorant without this average.

The cases after the large-$G$ estimate are as follows. If $U\le R^\delta$, proceed directly to Section~\ref{small}. If $U>R^\delta$, the first two rows below use the thinner bands.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Range of $H$ & Denominator & Estimate\\
\midrule
$H\ge R^{\delta/10}$ & any & uniform bound\\
$H<R^{\delta/10}$ & $b>R^{10\delta}$ & small exceptional area\\
$H<R^{\delta/10}$ & $b\le R^{10\delta}$ & block averaging\\
\bottomrule
\end{tabular}
\end{center}

\section{Bounds using the thinner bands}\label{thin}
\sectionmark{Thinner bands}

Assume $U>R^\delta$ and either $H\ge R^{\delta/10}$ or $b>R^{10\delta}$. Thus $H\gtrsim1$, since $a=b$ can only mean $a=b=1$. Put
\[
 N=U/H,\qquad H\lesssim\sqrt U,\quad
 N\gtrsim\sqrt U,\quad N\le R/b.
\]
For each $k$ the solutions have successive differences $(b,a)$ in $(n,m)$. We will bound the interval lengths in units of this step. When a length bound $N_1\ge R^\xi$ is available, the actual interval may be shorter. If its length is at least $R^{\xi/2}$, apply Proposition~\ref{arithprop} with $\xi/2$ and majorize its length by $O(N_1)$. Otherwise the divisor bound costs at most $N_1 R^{-\xi/2+o(1)}$. Hence for $ak\ne0$ on any such interval $I$ we have
\begin{equation}\label{trunc}
 \sum_{(n,m)\in I}r(n)r(m)\lesssim_\xi N_1\big(F_P(k)+R^{-\xi/16}\big).
\end{equation}
Intersecting with the allowed ranges of $n,m$ only shortens the interval. All uses have $|a|,b\lesssim R$, $|k|\lesssim R^3$. When $a=0$, $b=1$ and $k=m\ge1$, use the one-variable estimate with $r(k)$ outside the sum. When $k=0$ use the divisor bound.

\subsection{The transverse derivative}

Fix $s$ as above. If $|\beta|\ge C_2|1-\alpha|$ with $C_2$ sufficiently large depending on the disk, then $J_{nm}\lesssim1/U$ as before, also with the shifted band. For each $k$ the $n$'s are in an interval of length $O(R bG/H)$. Indeed if $H\lesssim bG$ this is automatic. Otherwise the identity
\[
Q(x)=c_*+(b\alpha-a)(n(x)-|X|^2)-2b\beta e\cdot x+b(1-\alpha)|x|^2
\]
gives the bound since $w'/G=o(1)$ and $|b\alpha-a|\asymp H/R$ in this second case. Thus each $k$ has $O(N)$ possible terms, and $|k-(c_*-bs)|\lesssim H$ gives $O(H)$ offsets. For $H\ge R^{\delta/10}$ use \eqref{trunc} and Lemma~\ref{av} on these offsets. If $a=0$ then $H\asymp\rho$ by $|bY-aX|+|b-a|\asymp H$, and the sum of the $r(k)$ costs $O(H)$ by Proposition~\ref{arithprop}. A possible $k=0$ contributes $O(R^{o(1)}/H)$ after division by $U$. The resulting bound is constant. For smaller $H$ the crude count $O(NH)=O(U)$ gives $O(R^{o(1)})$.

\subsection{Nearly tangent circles}

It remains to justify the same two conclusions where $|\beta|< C_2|1-\alpha|$. Then $D_0=|X-Y|\asymp U$, and distance $v$ from $x$ to the line $XY$ is bounded on the disk. For $v\asymp\gamma$ down to $\gamma_0=\sqrt{w'/G}$, with all $v\le\gamma_0$ grouped at the last scale, we have
\begin{equation}\label{tangencybound}
J_{nm,\gamma}\lesssim 1/(U\gamma),\qquad
 |b h(n)-an-(k+bs)|\lesssim bG\gamma^2,
\end{equation}
where $h(n)=(\sqrt n\pm D_0)^2$ is the tangent value of $m$ on the $n$-circle, with the sign corresponding to the arc in the disk. Indeed the absolute derivative in arclength is $2D_0v/\sqrt n$, and the distance in $m$ from its extremum is $O(Gv^2)$ by the cosine formula. At the last scale use the arc length $O(\gamma_0)$ divided by $Rw'$.

Here are additional details on the tangent values. The distance of the origin to $XY$ is $|X||\beta|/D_0=O(1)$ since $|\beta|< C_2|1-\alpha|$. The unit vector along $XY$ points, up to sign, within $O(1/R)$ of $X/|X|$. For each $n$ under consideration, the extremum on the side of the $n$-circle near the disk therefore lies within a fixed enlargement of it. Relative to this extremum the change in $m$ is bounded by
\[
 2D_0\big(\sqrt n-\sqrt{n-v^2}\big)\lesssim G v^2 .
\]
The band thickness $w'$ is at most $G\gamma^2$. For $\gamma>\gamma_0$ the arc bound in \eqref{tangencybound} follows from \eqref{arcder}. At the last scale $\gamma_0/(Rw')=1/(U\gamma_0)$. In particular no division by $v$ is made at an exact tangency.

Write $q(u)=bh(u)-au$ on the interval of $n$'s. The derivative of $h$ is $\alpha+O(G/R)$. To see this, at the tangent point $x_0$, within bounded distance of the disk, $Y-x_0=h'(n)(X-x_0)$, and $|h'(n)-1|=D_0/\sqrt n$. Projecting the vector equation onto $X/|X|$ gives $|\alpha-h'(n)|\le |1-h'(n)|\,|x_0|/|X|$. Also $|q''|\asymp bG/R^2$. If $H\gg bG$ with a sufficiently large constant, $|q'|\asymp H/R$, and \eqref{tangencybound} restricts the progression index to length $O(N\gamma^2)$ for each $k$. Otherwise $H\asymp bG$, and the lengths are bounded by
\begin{equation}\label{inverse}
C N\min\left(\gamma,\gamma^2\sqrt{H/|k-k_*|}\right)
\end{equation}
in at most two intervals for each $k$, with real $k_*$ the value of $q-bs$ where $|q'|$ is least on the interval. Indeed on either monotone branch $|q'|^2\gtrsim (H/R^2)|q-bs-k_*|$ by integration, and the square-root bound across the endpoint follows from the same inequality. In either case summing the lengths and adding endpoint roundings gives
\[
\#\{(n,m)\text{ contributing at scale }\gamma\}\lesssim U\gamma^2+N\gamma+H.
\]

For clarity, if $H\asymp bG$ set $Z_1=|k-k_*|$. A monotone branch of $q$ has inverse derivative bounded by $C R/\sqrt{H|q-bs-k_*|}$, by integrating the derivative of $(q')^2$ from the point of least $|q'|$. This works also if the least derivative occurs at an endpoint and does not vanish. Integrate over an interval of length $O(H\gamma^2)$ about $k$. When $Z_1\lesssim H\gamma^2$ this gives $O(R\gamma)$, and otherwise $O(R\gamma^2\sqrt{H/Z_1})$. Dividing by $b$ gives \eqref{inverse}, with the first bound used at $Z_1=0$. There are $O(1)$ nearest integers and $\sum_{1\le j\lesssim H} j^{-1/2}=O(\sqrt H)$, yielding the sum of lengths just displayed. The term $H$ accounts for rounding endpoints.

When divided by $U\gamma$, the last term is $O(R^{-\delta/4})$, since $H\lesssim\sqrt U$ and $U\gamma^2\ge R^{\delta/2}$. The divisor bound therefore gives $K\lesssim R^{o(1)}$ for all $H\gtrsim1$, and a bounded sum over $\gamma<R^{-\delta/100}$ when $H\ge R^{\delta/10}$.

Indeed the three terms after division are bounded by a constant times
\[
 \gamma+\frac1H+\frac{H}{U\gamma}.
\]
The first sums geometrically. The second costs $O((1+\log R)/H)$. The third uses $\sqrt U\gamma\ge R^{\delta/4}$. These estimates justify the power savings needed before applying the divisor bound on the small ranges.

\subsection{Summation with the arithmetic weights}

For the remaining ranges with $H\ge R^{\delta/10}$, the upper lengths used in \eqref{tangencybound}--\eqref{inverse} are $\gtrsim N\gamma^2\gtrsim R^{\delta/3}$ for relevant $k$, since the variation of $q$ is $O(H)$. Apply \eqref{twosum} as above with a fixed power threshold, using $r(k)$ in place of $F_P(k)$ if $a=0$ and the divisor bound if $k=0$. When weights in \eqref{inverse} are present, group $|k-k_*|$ dyadically between $R^{\delta/30}$ and $O(H)$. On each such interval \eqref{weightavg} gives bounded average, so the sum of the weighted lengths is $O(N\gamma^2 H)$, by the geometric sum of square roots. The $O(R^{\delta/30})$ closest terms and a possible $k=0$ contribute at most $R^{\delta/30+o(1)}N\gamma$ by the divisor bound. Division by $U\gamma$ and summation over $\gamma$ give $O(1)$. This proves the asserted bounds uniformly in $s$.

More explicitly, a shell $M\le |k-k_*|<2M$, $M\ge R^{\delta/30}$, contributes at most
\[
 C N\gamma^2\sqrt{H/M}\,M
\]
before division, since $P\le R^{20}$ is bounded by a fixed power of $M$ and the same is true of $|k|$. Lemma~\ref{av} therefore applies, and the additive term of \eqref{trunc} obeys the same bound. The sum over $M$ is $O(NH\gamma^2)$. For the closest terms the ratio after division is $O(R^{\delta/30+o(1)}/H)$, which absorbs the logarithmic number of scales. In the monotone case $H$ large compared with $bG$ there is no square-root weight. Use the full interval of offsets of length $O(H)$ directly.

\subsection{A large denominator and few offsets}

When $H<R^{\delta/10}$ but $b>R^{10\delta}$, the crude $R^{o(1)}$ bound suffices in \eqref{Lp}. Indeed $|a-b|\lesssim R^{\delta/10}$, and $|bY-aX|\lesssim R^{\delta/10}$. For fixed $t$ the possible $y$ lie in disks of radii $O(R^{\delta/10}/b)$, and $|X|\asymp|Y|$. Their total area is
$\lesssim R^{3\delta/10}\sum_{b>R^{10\delta}}b^{-2}\lesssim R^{-9\delta}$.
Only boundedly many dyadic radii are involved for fixed $t$. Thus this error is bounded in every fixed finite $L^p(dy)$.

To see explicitly the count in both orders, for each $b$ there are $O(R^{\delta/10})$ integers $a$ with $|a-b|\lesssim R^{\delta/10}$. Either $y$ is within $O(R^{\delta/10}/b)$ of $(a/b)t$ or it is within $O(R^{\delta/10}/|a|)$ of $(b/a)t$. These estimates are comparable since $|a|\asymp b$. The area estimate times $R^{o(1)}$ still tends to zero. This completes the two thinner-band cases.

\section{Small offsets and exceptional regions}\label{small}
\sectionmark{Exceptional regions}

\subsection{Blocks of consecutive progression terms}

We now have either $U\le R^\delta,\ a=b=1,\ H\lesssim R^\delta$, or $H<R^{\delta/10},\ b\le R^{10\delta}$. Use the original width $w$. In the latter case $a\ne0$, since $a=0$ would give $H\gtrsim |Y|\ge R^{1/5}$. For each $k$ break $n$ in its progression into blocks of $\lceil R^{\eta/4}\rceil$ consecutive terms. In each contributing block all the corresponding $n,m$ are positive and at most $R^{10}$, since the shifts are $O((b+|a|)R^{\eta/4})$ and $|a|\le b+O(H)$.

Smallness here concerns the range of the offsets. Individual $k$ can be large. In both branches $H\lesssim R^\delta$ and $b\le R^{10\delta}$. We revert to $w=R^{-1+\eta}$.

On the disk use coordinates $(u,z)=(n(x), e\cdot x)$ with Jacobian comparable to $R$. Moving $u$ at fixed $z$ over the block length in $u$, $O(bR^{\eta/4})$, changes $x$ by $O(bR^{\eta/4}/R)=o(1)$, and $Q(x)$ by $O(HbR^{\eta/4}/R)=o(bw)$. For fixed $z$, a contributing block thus has its whole continuous interval inside an enlarged disk and $|Q(x)-k|\le C_3 bw$. Using \eqref{twosum} on each block and integrating $z$, the contribution at $k\ne0$ is at most
\begin{equation}\label{block}
C (F_P(k)+1)\,
 \frac{|\{x\text{ in enlarged disk}:|Q(x)-k|\le C_3bw\}|}{bw}
 \lesssim \frac{F_P(k)+1}{H+bw}.
\end{equation}
The last inequality follows if the linear part of $Q$ dominates on the disk by slicing perpendicular to its level lines at zero. Otherwise $|b-a|\gtrsim H$ and completing the square gives the area bound for an annulus. The trivial area bound covers $H<bw$. For $k=0$ replace the numerator on the right by $R^{o(1)}$.

For details write $J=\lceil R^{\eta/4}\rceil$. At fixed $z$ attach to each block a half-open interval of $u$-length $bJ$ starting at the first $n$ of the block. These intervals are disjoint. If a term contributes, the whole interval is available in the enlarged disk, since solving for the coordinate along $X$ moves $x$ by $O(bJ/R)$. By the coefficient comparison preceding \eqref{offsets} the gradient is $O(H)$ there, and
\[
 \frac{H bJ/R}{bw}\lesssim R^{\delta+\eta/4-\eta}=o(1).
\]
Each marked block costs $O(J(F_P(k)+1))$ if $k\ne0$ and $JR^{o(1)}$ otherwise. Multiply by $1/(Rw)$, replace $J$ by the interval length divided by $b$ and integrate in $z$. The reverse change of variables costs $O(R)$, yielding \eqref{block}. In the quadratic case the area of a circular band is bounded by $\pi$ times its squared-radius width even if the lower endpoint is negative.

\subsection{Zero offset}

When $a\ne b$, $k=0$ cannot occur here. Indeed
\[
c_*=(a(a-b)/b)|X|^2+O((|a|R H+H^2)/b),
\]
so $|c_*|\gg H+bw$ from $a\ne0,\ |a-b|\ge1$ and the size restrictions. When $a=b=1$, let $D_0=|X-Y|\asymp H$. For fixed $t$, the condition $|c_*|\lesssim H+w$ implies, with $u=y-t$,
\[
|2t\cdot u+|u|^2|\lesssim |u|+w,\qquad |u|\lesssim R^\delta.
\]
For $|u|\le w$, the bound $R^{o(1)}/w$ has bounded $L^p$ norm for $1<p<2$. On shells $|u|\asymp d\ge w$ the angular fraction available at each fixed radius is $O(1/R)$, because the cosine lies in an interval of that length about a point near 0. Thus $R^{o(1)}/d$ has bounded $L^p$ norm on their union for the same range of $p$.

For $p=3/2$ the integral of the $p$-th power on the inner disk is $O(R^{o(1)}w^{2-p})$. At fixed $r=|u|\ge w$,
\[
 \left|\cos\angle(t,u)+\frac r{2|t|}\right|
 \lesssim\frac{r+w}{|t|r}=O(1/R).
\]
Summing the shell estimates $O(R^{-1+o(1)}d^{2-p})$ up to $C R^\delta$ gives $O(R^{-1+\delta(2-p)+o(1)})$. Only boundedly many radii $R$ arise for fixed $t$.

\subsection{An interval of integers with moving center}

It remains to sum \eqref{block} over $k\ne0$. We give details to obtain a uniform bound with an $L^p$ error even when the centers have unrelated sizes. First consider $H\gtrsim1$, subdivided dyadically as $H\asymp h$, $h\ge1$, with the lowest range enlarged by a fixed factor. The centers satisfy
\begin{equation}\label{disks}
|bY-aX|\lesssim h,\quad |a-b|\lesssim h,\quad
 |k-c_*|\lesssim h.
\end{equation}
Here $bw=o(1)$. Fix $t,a,b,h$ and one choice of which center is variable. Put $l=b$ if $y=Y$, $l=|a|$ if $y=X$. Then $y$ is confined to a disk of radius $O(h/l)$ centered at a nonzero scalar multiple $y_0$ of $t$. Whenever this case occurs, $|y_0|\asymp |y|\ge c R^{1/5}$, and the full disk has comparable radii since $h\lesssim R^\delta$. The function $c_*(y)$ varies over an interval of length $O(h|y_0|)$, and has derivative of size $\asymp l|y_0|$ along the direction of $y_0$. All relevant $|k|$ are bounded by a fixed power of $2h|y_0|$. Consequently
\begin{equation}\label{moving}
\int_{\mathrm{disk}}\left(\frac1h
       \sum_{0\ne k,\ |k-c_*(y)|\le C_4h}D(k)\right)^qdy
 \lesssim_q (h/l)^2
\end{equation}
for every fixed positive integral $q$. Indeed each $k$ is included on area $O((h/l)^2/|y_0|)$, and Lemma~\ref{mom} applies to the whole interval, after using the power mean inequality on the shorter sum. This estimate already accounts for all possible annuli with these fixed $t,a,b,h$.

Indeed $y_0=(a/b)t$ or $(b/a)t$ according to the order. Slicing parallel to $y_0$ at fixed $k$ costs length $O(h/(l|y_0|))$ and the transverse direction costs $O(h/l)$. Thus the integrated power mean bound is
\[
 \frac{C_q}{h}\frac{(h/l)^2}{|y_0|}
   \sum_{k\in I,\ k\ne0}D(k)^q ,
\]
where $I$ has length $O(h|y_0|)$. Its integers are bounded by a fixed power of $2h|y_0|$ because $|y_0|\gtrsim R^{1/5}$, $|a|+b\lesssim R^{10\delta}$ and $|t|\le2R$ whenever the disk contributes. Apply Lemma~\ref{mom}. Real $q\ge1$ follow by increasing to the next integer and applying H\"older.

\subsection{Summation over the approximations}

For $b\le (2h)^4$, \eqref{weightavg} and \eqref{block} give a constant plus $O(h^{-1/3})$ times the average in \eqref{moving}. The constant is used just once, since each pair has a single choice of progression. The positive part above a sufficiently large constant has bounded $L^p$ norm on the union over these choices. Indeed there are $O((2h)^5)$ choices of $a,b$ by \eqref{disks}, each disk has area $O(h^2)$, and the integral of the $p$-th power of that positive part is bounded by the sum of the $q$-th powers of the errors for any $q>p$, enlarging the constant by 1. Take $q>30$ to sum over dyadic $h$. For $b>(2h)^4$ and $b$ much larger than the implicit constant times $h$, $l\asymp b$, and $F_P(k)\lesssim_\epsilon b^\epsilon D(k)$. The sum of the $p$-th powers is bounded by
\[
C_\epsilon\sum_{h\ \mathrm{dyadic}} h^3\sum_{b>(2h)^4}b^{-2+\epsilon p}<\infty
\]
for small enough $\epsilon$, by \eqref{moving} and Hölder. Bounded exceptional choices of $h,b$ are covered by the same moment estimate.

Explicitly, if $Z(y)$ denotes the average in \eqref{moving}, in the first case the bound is $C_5+C_6h^{-1/3}Z(y)$. The $p$-th power of its positive part above $C_5+1$ is at most $(C_6h^{-1/3}Z(y))^q$ for $q>p$. Its integral summed over choices at this $h$ is $O_q(h^{7-q/3})$. In the second case the inner sum costs $O(h^{-4+4\epsilon p})$. After multiplication by $h^3$ the exponent is negative for $\epsilon p<1/4$.

\subsection{Arbitrarily close centers}

Finally, arbitrarily small $H$ requires $a=b=1$. In dyadic shells $D_0\asymp d<1$ only $O(1)$ nonzero $k$'s satisfy $|k-c_*|\lesssim d+w$. A contributing shell has $d\gtrsim1/R$ since $|c_*|\lesssim Rd$. As $y$ runs through that shell $|k|\lesssim Rd+1$, and the derivative of $c_*(y)$ along $t$ has magnitude $\asymp R$. Each $k$ is included on area $O(d(d+w)/R)$. The moment bound for $\sigma$ thus bounds the integral of the $p$-th power in \eqref{block} on this shell by
\[
C d^2(d+w)^{1-p}\lesssim d^{3-p}.
\]

Here $P=1$, so the sum of $\sigma(k)^p$ over $0<|k|\lesssim Rd+1$ is $O(Rd+1)$ by Lemma~\ref{mom}. Multiply by the area bound and $(d+w)^{-p}$ and use $Rd\gtrsim1$ on contributing shells. For $y=t$ only the zero offset occurs.

\begin{proof}[Completion of Proposition~\ref{geom}]
Take $p=3/2$. The last bound is summable over dyadic $d<1$. Together with the zero offset and the estimates for $H$ bounded below it controls the positive part above a fixed constant in the original-width cases. The thinner bands gave a constant or a bound on disks of small total area. The large transverse case and the widely separated case gave uniform bounds. Taking the largest of the required thresholds and adding the integrals of the exceptional terms proves \eqref{Lp}.
\end{proof}

Propositions~\ref{reg} and \ref{geom} establish Theorem~\ref{limit} by Section~\ref{pair}. We now turn to the sets outside its hypothesis.

\section{Correlation for rapidly decaying annular masses}\label{fast}
\sectionmark{Rapid decay}

In this section assume
\begin{equation}\label{rapid}
 s_A\le C_S A^{-1-\delta}\qquad(A=1,2,4,\ldots),\qquad 0<\delta\le 1/4 .
\end{equation}
We prove the correlation limit under \eqref{rapid} for sets of unbounded essential support. The argument uses only the unit-window bound \eqref{unit}, Lemma~\ref{translate}, the elementary disk estimate \eqref{gauss} and the divisor bound for $r(n)$. In particular, it is independent of the value of the exponent in Theorem~\ref{limit}.

\subsection{An estimate with one center fixed}

Let $\phi\ge0$ be smooth, supported in a fixed disk about zero. For dyadic $1\le\rho\le R$, $X\in\calA_R$ and a Borel function $0\le h\le1$ supported in $\calA_\rho$, put
\[
 I_X(h)=\int\phi(x)(B*h)(x)\dd B_X(x).
\]
Here and throughout this section we use the pointwise nonnegative representative
\[
 (B*h)(x)=\sum_{m\ge1}\frac{r(m)}{2\pi}
    \int_0^{2\pi} h(x+\sqrt m\,e_\theta)\dd\theta,\qquad
 e_\theta=(\cos\theta,\sin\theta).
\]
Only finitely many terms occur on the disk for this $h$. For any nonnegative Borel $u$ we have
\begin{equation}\label{disintegrate}
 \int \phi(B*u)(B*h)=\int u(X) I_X(h)\dd X
\end{equation}
by Tonelli, translation and the symmetry of $B$. Choosing a pointwise representative avoids restriction of an unspecified almost-everywhere equivalence class to a circle.

\begin{lem}\label{detlemma}
For $R$ sufficiently large and $0<H\le R$,
\begin{align}
 I_X(h)&\lesssim \rho H/R+
  \left(1+\rho R^{2/3}/H\right)\|h\|_1,\label{discversion}\\
 I_X(h)&\lesssim_\epsilon \rho H/R+
  R^\epsilon\left(1+\rho/H\right)\|h\|_1
  \qquad(\epsilon>0).\label{divversion}
\end{align}
Constants are independent of both radii, $X,H$ and $h$.
\end{lem}

\begin{proof}
In the displayed representative take $Y=x+\sqrt m\,e_\theta$. Write
\[
 \Delta=|\det(x-X,x-Y)|.
\]
For $x$ in the disk, $\sqrt n=|x-X|\asymp R$. Whenever $h(Y)\ne0$, $\sqrt m=|x-Y|\asymp\rho$, using $m\ge1$ for bounded $\rho$. The possible $m$ satisfy $|\sqrt m-|Y||\le B_0$ with $B_0$ the disk radius. When $Y$ varies over the whole annulus we may simply use $m\le C\rho^2$.

\paragraph{Small determinant.}
For fixed $x$ and $m$ the fraction of angles with $\Delta\le H$ is at most $C H/(R\sqrt m)$ by the sine formula, also when this bound exceeds one. Drop $h$ using $h\le1$. The estimate
\[
 \sum_{1\le m\le C\rho^2}\frac{r(m)}{\sqrt m}\lesssim \rho
\]
follows by grouping lattice points in annuli of radial width one. Integrating over $x$ using \eqref{unit} gives $O(\rho H/R)$. This bound includes every exact tangency.

\paragraph{The other intersections.}
On the circle about $X$ of radius $\sqrt n$ use arclength $u$ and write $x=x(u)$. The measure on this circle in $B_X$ is $r(n)\dd u/(2\pi\sqrt n)$. The map
\[
 (u,\theta)\longmapsto Y=x(u)+\sqrt m\,e_\theta
\]
has absolute Jacobian $\Delta/\sqrt n$, since the unit tangent at $x$ is perpendicular to $x-X$. On $\Delta>H$ this map is locally invertible, and the preimages at a given $Y$ are indexed by the intersections of the two circles. The coincident case contributes nothing here. Changing variables with multiplicity, the contribution is therefore
\begin{equation}\label{exactkernel}
 \frac1{4\pi^2}\int h(Y)\!
 \sum_{n,m\ge1} r(n)r(m)
 \sum_{\substack{|x-X|^2=n,\ |x-Y|^2=m\\
                  x\ \mathrm{in\ the\ disk},\ \Delta>H}}
      \frac{\phi(x)}{\Delta}\dd Y .
\end{equation}
One can apply the ordinary change of variables on a countable disjoint partition subordinate to neighborhoods of invertibility. There is no product of singular measures in this argument.

Fix $Y$ and $m$. On the $m$-circle about $Y$ let $s$ denote arclength and put $v(s)=|x(s)-X|^2$. Then
\[
 |v'(s)|=2\Delta/\sqrt m .
\]
The part inside the disk with $\Delta>H$ splits into a bounded number of arcs where $v$ and $\Delta$ are both monotone. Indeed $v$ is affine in a cosine of the angle and $\Delta$ is a constant times the absolute sine, up to a common shift. The disk cuts out at most one circular interval or the whole circle. Its total available arclength is bounded in terms of $B_0$ alone, by the chord bound for large circles and circumference for bounded circles.

On each arc, with image interval $J$ under $v$, define $W(v)=1/\Delta$. This weight is monotone, bounded by $1/H$, and
\[
 \int_J W(v)\dd v=\frac{2}{\sqrt m}\int_{\rm arc}\dd s\lesssim 1/\rho .
\]
The bound \eqref{gauss} gives $\sum_{1\le n\le u} r(n)=\pi u+O(R^{2/3})$ on $J$, where $u\asymp R^2$. Partial summation against $W$ gives
\[
 \sum_{n\in J\cap\Z}r(n)W(n)\lesssim 1/\rho+R^{2/3}/H.
\]
Endpoint choices are harmless by the same bound on jumps. Alternatively, use $r(n)\lesssim_\epsilon R^\epsilon$ and the discrepancy at most one for counting integers, obtaining $O_\epsilon(R^\epsilon(1/\rho+1/H))$. In both estimates we bound $\phi$ by its supremum before summing. At fixed $Y$ the available $m$ have total weight $\sum_m r(m)\lesssim\rho$ by the unit-square bound in an annulus of width $2B_0$. Summing over the arcs and these $m$ in \eqref{exactkernel} proves the two estimates.
\end{proof}

\subsection{A uniform estimate and the order of the radii}

Fix $0<\kappa<\min(\delta/2,1/30)$ and take $H=R^{1-\kappa}/\rho$. In \eqref{discversion}, if $\rho\le R^{1/10}$, then
\[
 \rho R^{2/3}/H=\rho^2 R^{-1/3+\kappa}
 \le R^{-2/15+\kappa}.
\]
Consequently, for all such $h$,
\begin{equation}\label{innerapprox}
 I_X(h)\lesssim R^{-\kappa}+\|h\|_1
 \qquad(\rho\le R^{1/10}).
\end{equation}
For $R^{1/10}<\rho\le R$ use \eqref{divversion} and \eqref{rapid} with $h=f_\rho$. Apart from $O(R^{-\kappa})$, the bound is
\[
 \lesssim_{S,\epsilon} R^\epsilon
 \left(\rho^{-1-\delta}+R^{-1+\kappa}\rho^{1-\delta}\right)
 \le C_{S,\epsilon}R^\epsilon
 \left(R^{-(1+\delta)/10}+R^{\kappa-\delta}\right).
\]
Taking $\epsilon>0$ sufficiently small proves, in the two ranges together, that for some $\lambda>0$
\begin{equation}\label{fullinner}
 I_X(f_\rho)\lesssim_{S,\phi}s_\rho+R^{-\lambda}
 \qquad(1\le\rho\le R,\ X\in\calA_R).
\end{equation}
The small-determinant cost was paid before estimating any reciprocal Jacobian. In particular \eqref{fullinner} also holds for two equal radii.

\begin{proof}[Proof of Theorem~\ref{all}]
If \eqref{heavy} holds we are done by Theorem~\ref{limit}. Otherwise \eqref{rapid} holds with $\delta=\min(\varepsilon_0,1/4)$. Since $s_T\to0$ and infinitely many masses are positive, there are arbitrarily large dyadic $T$ such that
\begin{equation}\label{maxmass}
 s_T>0,\qquad s_A\le s_T\quad\text{for every dyadic } A>T .
\end{equation}
Indeed the supremum on any tail is positive and attained. Use an increasing sequence of these maximizers. The first limit \eqref{weak} follows from Lemma~\ref{translate} after averaging over $X$ with density $f_T/s_T$.

For fixed $A$ and $T$ sufficiently large, take $0\le u\le1$ smooth with compact support in the interior of $\calA_A$ approximating $f_A$ in $L^1$. Such approximations exist by trimming a thin neighborhood of the boundary and mollifying. The function $\phi(B*u)$ is smooth and compactly supported. By \eqref{weak},
\[
 \frac1{s_T}\int\phi(B*f_T)(B*u)\longrightarrow\int\phi(B*u).
\]
Replacing $u$ by $f_A$ costs at most $C(T^{-\kappa}+\|u-f_A\|_1)$ on the left by \eqref{disintegrate} and \eqref{innerapprox} applied to $|u-f_A|$, and $C\|u-f_A\|_1$ on the right by \eqref{unit}. This proves the limit for each fixed $A$.

For the infinite sum put
\[
 P_{T,A}=\frac1{s_T}\int\phi(B*f_T)(B*f_A).
\]
By \eqref{disintegrate} and \eqref{fullinner}, for $A\le T$ we have $P_{T,A}\lesssim s_A+T^{-\lambda}$. For $A>T$ integrate first against the outer density $f_A$. The two factors in the original integral commute, so
\[
 P_{T,A}\lesssim\frac{s_A}{s_T}(s_T+A^{-\lambda})
 \le s_A+A^{-\lambda}
\]
by \eqref{maxmass}. For dyadic $M<T$ this gives
\[
 \sum_{A>M}P_{T,A}
 \lesssim \sum_{A>M}s_A+(1+\log T)T^{-\lambda}
             +\sum_{A>T} A^{-\lambda}.
\]
All sums over radii are dyadic. The last two terms tend to zero and the first tends to zero as $M\to\infty$. The tail on the limiting side is bounded by $C\sum_{A>M}s_A$ by \eqref{unit}. Thus Tonelli and the fixed-annulus limits give \eqref{corr}. The argument for nonnegative cutoffs extends by linearity to every smooth compactly supported test, with the same sequence. This proves Theorem~\ref{all} and completes the proof of Theorem~\ref{main} by Section~\ref{reduction}.
\end{proof}

\section*{Methodology}
OpenAI Codex developed the arguments under human direction, searched the literature, drafted the manuscript and performed informal checks. An earlier argument incorrectly inferred divergence of the first moment from \cite{KW}. Section~\ref{fast} addresses the complementary case directly. The arguments are analytic. There is no claim of independent human review or formal verification.

\appendix
\section{The derivative test}\label{vdc}
\sectionmark{Derivative test}
This is the version used for line segments in Lemma~\ref{annular}. See \cite{GK} for the general method.

We recall a short proof of the form of van der Corput's test used here. If a real $C^l$ phase $F$ on an interval of length $N$ satisfies
\[
\Lambda\le |F^{(l)}|\le C\Lambda,\qquad
 N^{-l+\epsilon}\le\Lambda\le N^{-\epsilon},
 \qquad l\ge2,\quad 0<\epsilon<1/4,
\]
then the sum of $e^{2\pi iF(n)}$ on that interval is $O(N^{1-c})$ with $c>0$ depending on $l,\epsilon$. For $l=2$, $F'$ is monotone with range of length $O(N\Lambda)$. Split where $F'$ is within $\sqrt\Lambda$ of an integer and on the complementary intervals. Each of the first intervals has length $O(\Lambda^{-1/2})$. Each complementary interval contributes $O(\Lambda^{-1/2})$ as well, by summing the successive differences of the exponentials against $(e^{2\pi i(F(n+1)-F(n))}-1)^{-1}$. The increments are monotone in a single interval between integers at distance at least $\sqrt\Lambda$ from both ends, so these reciprocals have supremum and total variation $O(\Lambda^{-1/2})$, by the cotangent formula. The result follows from the bound $O(N\sqrt\Lambda+\Lambda^{-1/2})$.

For $l\ge3$, write $\Lambda=N^{-v}$ and choose
\[
\alpha=\max(\epsilon/4,v-(l-1)+\epsilon/2),\qquad H=\lfloor N^\alpha\rfloor .
\]
Then $\alpha\le1-\epsilon/2$ and $\alpha\le v-\epsilon/2$. For $HN^{-\epsilon/8}\le h\le H$, the $(l-1)$-st derivative of $F(x+h)-F(x)$ is between $h\Lambda$ and $Ch\Lambda$ in absolute value by constant sign. Thus the induction hypothesis applies with $\epsilon/4$ on the common interval of length $N-h\sim N$. If $S$ denotes the original sum and $S_h$ the corresponding difference sum, averaging $H$ translates of the sequence extended by zero, followed by Cauchy--Schwarz and expansion, gives
\[
|S|^2\lesssim N^2/H+(N/H)\sum_{1\le h\le H}|S_h|.
\]
Using the trivial bound for smaller $h$ now yields the power saving.

\section{Elementary sieve and prime bounds}\label{selberg}
\sectionmark{Sieve and prime bounds}

\subsection{Selberg's inequality}
Write $X$ for the interval length in the sieve used in Lemma~\ref{primitive}. Omit primes with no forbidden classes. If every class at some prime is forbidden the answer is zero. Otherwise the following argument gives the estimate. For general treatments see \cite{IK,FI}.

Here is the elementary quadratic-form argument. Work with squarefree integers supported on primes $p\le z$ with $0<\omega_p<p$, writing $g_p=\omega_p/p$, $h_p=g_p/(1-g_p)$ and extending multiplicatively to $g_d,h_d$. Write
\[
G_r(U)=\sum_{d\le U,\ (d,r)=1}h_d,\qquad G=G_1(D),\qquad D=X^{1/10}.
\]
For $d\le D$ take
\[
\lambda_d=\frac{\mu(d)h_d}{g_d}\frac{G_d(D/d)}{G}.
\]
Then $\lambda_1=1$, and $|\lambda_d|\le1$ since $\prod_{p\mid d}(1+h_p)G_d(D/d)\le G$ by expanding. Let $1_d(u)$ indicate membership in the forbidden classes at every prime dividing $d$. The sifted indicator is at most $(\sum_{d\le D}\lambda_d1_d(u))^2$. Counting residue classes gives an upper bound of
\[
X\sum_{d,e\le D}\lambda_d\lambda_e g_{[d,e]}
       + O\left(\left(\sum_{d\le D}\tau(d)\right)^2\right).
\]
The quadratic form equals
\[
\sum_{r\le D}h_r^{-1}
       \left(\sum_{r\mid d,\ d\le D}\lambda_d g_d\right)^2=1/G .
\]
Indeed $g_{[d,e]}=g_d g_e\sum_{r\mid(d,e)}h_r^{-1}$, and the inner sum equals $\mu(r)h_r/G$ upon expansion, since $\sum_{r\mid d,\ d\mid n}\mu(d)$ vanishes for squarefree $n\ne r$. Under the product weights proportional to $h_d$ without truncation, the mean of $\log d$ is $\sum_{p\le z}g_p\log p\lesssim\log z$ by Chebyshev's bound. Thus $G\ge \frac12\prod_{p\le z}(1-g_p)^{-1}$ when $z\le X^{c_0}$ with small absolute $c_0$. The error $O(D^2(1+\log D)^2)$ is absorbed since $\prod_{p\le z}(1-g_p)\gtrsim(2+\log z)^{-C}$ by the same prime bound and partial summation.

\subsection{The baseline prime product}\label{prime}
The only arithmetic-progression prime estimate needed here is $\sum_{p\le x}\chi_4(p)/p=O(1)$. To see it, take $s=1+1/\log x$ for $x\ge3$. The alternating odd-denominator series for $L(s,\chi_4)$ lies between $1-3^{-s}$ and 1, so the absolutely convergent Euler product gives $\sum_p\chi_4(p)p^{-s}=O(1)$ by taking logarithms. Replacing $p^{-s}$ by $p^{-1}$ below $x$ costs at most
\[
(\log x)^{-1}\sum_{p\le x}(\log p)/p=O(1).
\]
By Chebyshev's estimate and partial summation the discarded tail is bounded by
$O(1+\int_x^\infty t^{-s}(\log t)^{-1}dt)=O(1)$,
using $u=\log t/\log x$. This proves the required bound and hence the boundedness of the baseline product, since terms of order $p^{-2}$ are summable.

\clearpage
\phantomsection

\end{document}